\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor,tikz}
\definecolor{ink}{HTML}{154F65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Consistent low-rank approximation with linear dependence on rank},pdfauthor={Kunal Tyagi}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\eps}{\varepsilon}

\newcommand{\ii}{\mathrm i}

\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}

\allowdisplaybreaks[1]
\definecolor{rust}{HTML}{9A4628}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\topk}{\Lambda_k}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\rec}{\mathcal M}
\newcommand{\nuc}[1]{\left\lVert#1\right\rVert_*}
\title{\bfseries Consistent low-rank approximation\\with linear dependence on rank}
\author{Kunal Tyagi\\[2pt]\small\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}}
\date{30 December 2026 \quad$\cdot$\quad Fourth revision}
\begin{document}
\maketitle
\begin{abstract}
For integer rows of length $d$ and entry magnitude at most $M$, we maintain a rank-$k$ subspace with squared projection error at most $1+\eps$ times optimal after every row. The sum of squared Frobenius distances between consecutive projectors is $O((k/\eps)\log(2ndM))$ over $n$ rows. A deterministic algorithm uses $O(d\min(d,k/\eps)\log(2ndM/\eps))$ working bits, without a condition number assumption. When the rank is $k+h<2k$, we spend extra precision on just $h$ omitted directions. For $k<n$, $d>k$ and entries bounded by $n^4$ we prove a lower bound of order $\min(n-k,(k/\eps)\log n)$ even with hindsight and accuracy in expectation. Exact optimality behaves differently. For $n>k$, writing $w=\min(k,d-k,n-k)$, the supremum of a single change between unique optima is $2w$ and the worst offline total is $\Theta((n-k)w)$. A single insertion at target rank five can cost more than eight. A growing binary path with $n=3k-1$ forces $\Omega(n\log k)$ total change with polynomial condition number. These examples contradict previously stated bounds for exact updates. We also prove a dimension-free coupling for subspaces with prescribed mean and neighboring random ranks.
\end{abstract}

\section{The cost of changing a subspace}

Consider rows $x_t^\top$ of a data matrix arriving one at a time. A new leading subspace can differ sharply from its predecessor when two eigenvalues cross. Replacing the subspace can be expensive even when the best error barely changes. Woodruff and Zhou~\cite{wz} ask for an accurate answer at every prefix with small cumulative change.

Let $S_t=\sum_{j\le t} x_j x_j^\top$ and let $\topk(S)$ denote the sum of the largest $k$ eigenvalues. Write $C_t=\tr S_t-\topk(S_t)$. After observing row $t$ the algorithm must return an orthogonal projector $P_t$ of rank $k$. An orthonormal basis or a description of its subspace suffices. For a general row factor $V$ in the formulation of~\cite{wz}, orthogonal projection onto its row span can only decrease reconstruction error relative to $V^\top V$ and preserves the charged projector. Define
\[
 L_t(P)=\tr S_t(I-P)=\sum_{j\le t}\|(I-P)x_j\|^2,\qquad
 \rec_n=\sum_{t=2}^n\|P_t-P_{t-1}\|_F^2 .
\]
Here $\|\cdot\|_F$ and $\|\cdot\|_*$ denote the Frobenius and nuclear norms. Eigenvalues are in nonincreasing order, with multiplicity.

\begin{theorem}\label{main}
For $1\le k<d$, $0<\eps\le1$, $M\ge1$, and any rows in $\ZZ^d$ with $\|x_t\|_\infty\le M$, a deterministic one-pass algorithm satisfies
\[
 L_t(P_t)\le (1+\eps)C_t\quad(1\le t\le n),\qquad
 \rec_n=O\left(\frac{k}{\eps}\log(2ndM)\right).
\]
It needs neither $n$ nor $M$ in advance. With $\ell=\min(d,\lceil12k/\eps\rceil)$, it stores $O(d\ell)$ real numbers. Each update needs $O(d\ell^2)$ arithmetic operations and a constant number of exact symmetric eigendecompositions of order $O(\ell)$.
\end{theorem}

For $k=d$ the identity is exact. The guarantees hold for every sequence, including rows selected from previous answers. For real inputs the analysis gives a volume-dependent bound in Section~\ref{variation}. Theorem~\ref{main} uses exact spectral operations. Section~\ref{bits} gives a separate algorithm with the same movement and loss bounds.

\paragraph{Finite memory.}
Theorem~\ref{finite} uses $O(d\min(d,k/\eps)\log(2ndM/\eps))$ bits including scratch space, with $d\,\operatorname{poly}(k,1/\eps,\log(2ndM))$ bit operations per row. An integer matrix can have a positive residual exponentially small in $k$. The algorithm stores selected covariance columns exactly while rank is low. It chooses a subspace at ordinary precision, filters only the omitted directions at higher precision and later switches to a rounded sketch. The real-arithmetic algorithm of Theorem~\ref{main} has the simpler operation count and is the basis of the comparisons in Section~\ref{tests}.

\begin{theorem}\label{lb}
For $n\ge256$, $1\le k<n$, $d\ge k+1$ and $0<\eps\le1$, there is a fixed integer stream with $M=n^4$ such that any joint law of projectors of rank at most $k$ with $\E L_t(P_t)\le(1+\eps)C_t$ separately for every $t$ satisfies
\[
 \E\rec_n\ \ge\ \frac1{120}\min\{n-k,(k/\eps)\log n\}.
\]
This holds even if all rows are given in advance.
\end{theorem}

\begin{corollary}\label{optimal}
For $M=n^4$, $d=k+1$ and the range of Theorem~\ref{lb}, the offline minimax order is $\min\{n-k,(k/\eps)\log n\}$. The online and offline orders both equal $(k/\eps)\log n$ whenever $n-k\ge(k/\eps)\log n$.
\end{corollary}
\begin{proof}
An offline rule may fix any completion of the first $k$ rows through prefix $k$ and then take exact leading projectors, for cost at most $2(n-k)$ in codimension one. Theorem~\ref{main} gives the other upper bound. Apply Theorem~\ref{lb} to both models.
\end{proof}

\paragraph{Comparison.}
Theorem 1.3 of Woodruff and Zhou~\cite{wz} gives $k^{3/2}\eps^{-2}\operatorname{polylog}(ndM)$ recourse for bounded integer input, with a space guarantee in bits. Their Theorem 1.2 states $O(k\eps^{-2}\log^3 n)$ for polynomial online condition number. Theorem~\ref{main} improves the dependence of recourse on $k$ and $\eps$ in the integer setting. Their accompanying remark gives $(kd/\eps)\operatorname{polylog}(ndM)$ bits and amortized update time linear in $d$ times a polynomial in the remaining parameters and logarithms. Theorem~\ref{finite} supplies a bit bound for the improved movement rate. Their Theorem 1.4 states an offline lower bound on real inputs for $\eps>(\log n)/n$. We give an independent construction for bounded integers. In general, endpoint separation alone cannot bound cumulative squared distance below by a comparable amount, since a rotation divided into $m$ equal steps costs $O(1/m)$. Our construction forces changes on consecutive rows.

Hara and Yoshida~\cite[Algorithm~1 and (2)]{hy} already maximize retained variance with a bonus for overlap with the previous subspace. Their matrix $S_t-\lambda(I-P)$ has exactly the leading subspaces of $S_t+\lambda P$. Their Lemmas~3.1--3.2 give an additive $O(\lambda k)$ variance error and a movement bound in terms of final retained variance divided by $\lambda$. Tuning to that final scale gives a relative guarantee on retained variance. The residual can be arbitrarily smaller, even zero. Here the scale varies with the prefix, the covariance is sketched and spectral constraints force selected directions in or out. Clipping controls the resulting movement. The integer lower bound concerns relative residual error at every prefix.

An earlier formulation of consistency in online $k$-clustering counts changes while keeping a constant approximation~\cite{lv}. Here the charge depends on the angles between successive answers, and the residual guarantee can be arbitrarily close to one. Subspace tracking methods such as PETRELS~\cite{petrels} fit changing subspaces to partially observed data with a discount on older observations. Our loss weights all rows of the prefix equally.

\paragraph{Exact answers.}
Section~\ref{train} proves the exact worst-case movement order and identifies a problem with the one-row assertion used in~\cite{wz,gemini}. With $k=5$ a single new row can cost more than nine. Exact optima on both sides are unique. The example uses the full distribution of angles between leading subspaces. Our relative-error results are independent of the disputed assertion.

\paragraph{Approach.}
On the free coordinates of a sketch, maximize current fit with a small bonus for overlap with the old answer. Large eigenvalues make this natural objective hard to telescope. We prove that the bonus still pays for movement if we measure progress using a bounded score, even when selected directions are forced in or out. To bound variation of that score, we normalize by a scalar selected from the entire leading spectrum. This avoids multiplying a potentially enormous logarithm of the smallest eigenvalue by $k$.

Lemma~\ref{clipping} is the common step in two arguments. In Sections~\ref{algorithm} and~\ref{variation} its trace term pays for a deterministic change of subspace as the sketch evolves. In Section~\ref{round} we instead clip a dual matrix, so that the same term charges movement to the nuclear distance between two prescribed means. This gives a matrix analogue of rounding with a prescribed total in the randomized $k$-server proof~\cite{server}. Theorem~\ref{main} does not require the coupling in Theorem~\ref{couple}.

A natural alternative is to wait until an answer loses accuracy and then compute exact principal components. Section~\ref{refresh} proves a quadratic movement lower bound even if a rule of this form may also refresh early and knows the whole stream. This distinction depends on which subspaces are available at a refresh.

\section{Clipping the comparison}

For a symmetric $Y$, define $\clip_{a,b}(Y)$ by restricting its eigenvalues to $[-a,b]$. Either parameter may be infinite. Write $\Lambda_j$ for the sum of the top $j$ eigenvalues with $\Lambda_0=0$. A count includes multiplicities.

\begin{lemma}\label{clipping}
Let $P$ be any projector, and suppose $Y$ has at most $j$ positive and at most $d-j$ negative eigenvalues. Set $H=Y+P$. For any rank-$j$ projector $Q$ put $\Delta=\Lambda_j(H)-\tr HQ$. For $a,b\ge8$,
\[
 \tfrac12\|Q-P\|_F^2
 \le \tr\clip_{a,b}(Y)(Q-P)+\Delta+\tfrac12|j-\tr P|.
\]
\end{lemma}
\begin{proof}
First consider an auxiliary symmetric $H$ and a projector $B$. We claim that for $b\ge8$,
\begin{equation}\label{oneclip}
 \tr B(H+B-(b+1)I)_+\le \tr B(H-I)_+ .
\end{equation}
The positive part is spectral. Put $J=H+B$, $f(s)=(s-b-1)_+$ and let $r_i,e_i$ and $s_j,u_j$ be the eigenvalues and orthonormal eigenvectors of $J$ and $H$, respectively. The identity
\[
 e_i^\top B u_j=(r_i-s_j)e_i^\top u_j
\]
lets us estimate a trace even though $H$ and $B$ need not commute. With $E=\ind_{J>(b+1)I}$ and $D=\ind_{H>(b+1)I}$,
\begin{align*}
 \tr B(f(J)-f(H))
 &=\sum_{i,j}(r_i-s_j)(f(r_i)-f(s_j))|e_i^\top u_j|^2\\
 &\le \tr BE+\tr BD .
\end{align*}
Indeed each summand is at most $|e_i^\top Bu_j|^2$, and vanishes off the indicated rows and columns. Sum squares using $B^2=B$.

Let $U=\ind_{H>6I}$. The same entry identity across a gap of at least three gives
\[
 \|E(I-U)\|_F\le\tfrac13\|EB\|_F,\qquad
 \|EB\|_F\le\|UB\|_F+\tfrac13\|EB\|_F .
\]
Thus $\tr BE+\tr BD\le(9/4+1)\tr BU$. The difference $(H-I)_+-f(H)$ dominates $5U$, proving~\eqref{oneclip}.

Return to $H=Y+P$. Since $Y\preceq H\preceq Y+I$, there is a threshold $t\in[0,1]$ separating the largest $j$ eigenvalues of $H$ from the rest. This includes $j=0,d$. In the eigenbasis of $H$ the missed weights above $t$ and the surplus weights below $t$ give
\begin{align*}
 \Lambda_j(H)-\tr HP-t(j-\tr P)
 &=\tr(I-P)(H-tI)_++\tr P(tI-H)_+\\
 &\ge \tr(I-P)(H-I)_++\tr P(-H)_+\\
 &\ge \tr(I-P)(Y-bI)_++\tr P(-Y-aI)_+ .
\end{align*}
Apply~\eqref{oneclip} first to $H,I-P$ and next to $I-H,P$. An infinite cutoff simply deletes the corresponding last term. Since $0\preceq Q\preceq I$, the last line dominates $\tr(Y-\clip_{a,b}(Y))(Q-P)$. Substitute $\Lambda_j(H)=\tr HQ+\Delta$ and use
$2\tr P(P-Q)=\|P-Q\|_F^2+\tr P-j$. The remaining rank term is $(1/2-t)(j-\tr P)$, as required.
\end{proof}

\paragraph{Forcing entire spectral subspaces.}
At equal ranks, one can impose hard inclusion on eigenvectors of $Y$ with eigenvalues at least $b$, or hard exclusion on those at most $-a$. A maximizer of $\tr HQ$ subject to these conditions satisfies Lemma~\ref{clipping} with the term $\Delta$ removed. To see this, let $E,D$ be the forced-in and forced-out projections. Add $m(E-D)$ to $Y$. This preserves the sign counts and the clipped matrix. After subtracting the constant $m\tr E$, the modified objective at $W$ is
\[
 \tr HW-m\{\tr E(I-W)+\tr DW\}.
\]
Top-$j$ selection for $Y$ is feasible. Compactness implies that the maximum tends to the constrained maximum as $m\to\infty$. Indeed the penalty in braces tends to zero at any sequence of maximizers, and every limit point is feasible. The modified deficit of any fixed constrained optimizer therefore tends to zero. This also covers every choice in a tied eigenspace.

\section{Maintaining the sketch and the subspace}\label{algorithm}
\subsection{The covariance and its scale}

Suppress $t$ when unambiguous. Store $E_t=\tr S_t$ and a thin factor of a positive matrix $B_t$, initialized at zero. The update is the covariance form of Frequent Directions~\cite{fd}. With $D_t=B_{t-1}+x_tx_t^\top$, put
\[
 \delta_t=\begin{cases}\lambda_\ell(D_t)&\ell<d,\\0&\ell=d,\end{cases}
 \qquad B_t=(D_t-\delta_t I)_+,\qquad
 \beta_t=\sum_{s\le t}\delta_s .
\]
The dense branch uses $B_t=S_t$. Otherwise the rank before shrinking is at most $\ell$ and the rank afterwards is below $\ell$.

Write $\lambda_i=\lambda_i(B_t)$, $\mu_i=\lambda_i+\beta_t$ for $i\le k$ and $C'_t=E_t-\topk(B_t)$. Each $\mu_i$ is nondecreasing because $B_t+\beta_t I$ increases in positive semidefinite order. Also $C'_t$ is nondecreasing since adding a row can increase $\topk$ by at most its squared norm. The sketch estimates are
\begin{align}
 0\preceq S_t-B_t\preceq\beta_t I,\qquad
 &\tr(S_t-B_t)=\ell\beta_t , \label{fd1}\\
 C_t\le C'_t\le C_t+k\beta_t,\qquad
 &\ell\beta_t\le C'_t,\qquad C'_t\le C_t/(1-\eps/12). \label{fd2}
\end{align}
Each nonzero shrink removes $\delta_t$ on $\ell$ axes. This proves~\eqref{fd1} by summation. Comparing the two leading eigenvalue sums gives~\eqref{fd2}, since $k/\ell\le\eps/12$ whenever shrinking is enabled.

While $C'_t=0$, the sketch is exact by~\eqref{fd1}--\eqref{fd2}. Maintain a $k$-space containing the row span, starting with any $k$-space. Keep it if it contains $x_t$. Otherwise the old row span has dimension at most $k-1$ since the enlarged span has dimension at most $k$. First drop a unit direction orthogonal to the old row span inside the answer. Call the remaining $(k-1)$-space $H$. Insert the residual $x_t-\Pi_H x_t$ after dividing by its nonzero norm, where $\Pi_H$ projects onto $H$. The new answer contains the old rows and $x_t$. The two answers share $H$, so squared movement is at most two. This happens only on a rank increase, at most $k$ times. Equivalently for the bound, complete the enlarged row span inside the span of the previous answer and $x_t$. Two $k$-spaces in this joint space intersect in dimension at least $k-1$.

Let $t_0$ be the first time $C'_t>0$. If it never occurs the algorithm is done. From $t_0$ onward define the water level $v=v_t$ by
\begin{equation}\label{water}
 \sum_{i=1}^k(v-\mu_i)_+=C'_t .
\end{equation}
There is a unique solution above $\mu_k$. It is nondecreasing, since both the budget and the shifted eigenvalues are nondecreasing. Also $C'\le kv$, $\beta\le v/12$ and $v\le\mu_k+C'\le 2 E_t$. Scan the shifted values from smallest to largest to find the level.

\subsection{One update}

Keep one of two modes. The reason for retaining the current mode near the midpoint is given in Section~\ref{variation}. Let $r_t=\mu_k/v$ and $\eta=\eps/96$.
\begin{enumerate}
\item At $t_0$ return a top-$k$ projector $U_{t_0}$ of $B_{t_0}$. Start in low mode if $r_{t_0}\le1/2$ and high mode otherwise.
\item Later, switch from low to high if $r_t>2/3$, or from high to low if $r_t<1/3$. On changing mode use $P=U_{t-1}$, a top-$k$ projector of the previous sketch. Otherwise use the previous output $P=P_{t-1}$. This internal substitution never changes an answer already given.
\item In low mode require inclusion of the eigenspace of $B_t$ at or above $5v/6$. In high mode require exclusion of its eigenspace at or below $v/8$.
\item Among the rank-$k$ projectors obeying this requirement return any $Q=P_t$ maximizing
\[
 \tr (B_t+\eta v P)Q.
\]
This means taking the required number of leading eigenvectors after compression to the free space. Break ties deterministically.
\end{enumerate}

All operations fit in the span of the sketch and the prior. In low mode, if $h$ axes are forced in, the prior compressed away from those axes has rank at least $k-h$. In high mode the allowed space lies in the sketch range and contains at least $k$ axes. Thus there are enough columns without computing a full basis of the null space. Factoring the sketch plus the incoming row and orthogonalizing the joint span of the updated sketch and prior gives the resource counts of Theorem~\ref{main}.

\begin{lemma}\label{accuracy}
Every $Q$ returned at or after $t_0$ satisfies
\[
 L_t(Q)\le(1+5\eps/22)C_t,\qquad
 \|Q-U_t\|_F^2\le24C'_t/v_t
\]
for any top-$k$ projector $U_t$ of the sketch.
\end{lemma}
\begin{proof}
In low mode $\lambda_k\le2v/3$. Every top axis that is free has $\mu_i<(5/6+1/12)v$, so there are at most $12C'/v$ such axes by~\eqref{water}. In high mode $\lambda_k\ge(1/3-1/12)v=v/4$. Every allowed bottom axis has $\lambda_i>v/8$, so at most $8C'/v$ of them exist by the sketch tail bound $\tr B-\topk(B)\le C'$.

In either case $U_t$ is feasible. Two feasible projectors coincide on the forced space. In a free space of dimension $m$ with required rank $j$, the positive part of their difference has rank at most $\min(j,m-j)$ by comparison with the first projector and the complement of the second. Its norm is at most one. Thus
\[
 \tr(Q-U_t)_+\le12C'/v,\qquad
 \|Q-U_t\|_F^2\le \nuc{Q-U_t}\le24 C'/v .
\]
Comparing objectives and using $\tr P(Q-U_t)\le\tr(Q-U_t)_+$ gives
\[
 L_t(Q)\le E_t-\tr B_t Q
 \le C'_t+12\eta C'_t
 \le\frac{1+\eps/8}{1-\eps/12}C_t .
\]
The last fraction is at most $1+5\eps/22$. At initialization the comparison holds trivially.
\end{proof}

\section{From one update to the entire stream}\label{variation}

\subsection{Two fixed scores}

For the proof choose a smooth probability density supported inside each of the indicated intervals. One can rescale a fixed smooth bump. Use the following nondecreasing scores on $x\ge0$, with independent endpoints when two are used:
\begin{align*}
 g_L(x)&=\E\min(x,A), &&A\in[3/4,5/6],\\
 g_H(x)&=\E\min(\max(x,D),A), && D\in[1/8,1/6],\quad A\in[2,3].
\end{align*}
No endpoint is sampled by the algorithm. With $g$ the current mode's score,
\begin{equation}\label{pay}
 \tfrac{\eta}{2}\|Q-P\|_F^2\le \tr g(B_t/v_t)(Q-P).
\end{equation}
Indeed use $Y=(B_t-\lambda_k I)/(\eta v_t)$ in Lemma~\ref{clipping}. On the original scale each finite endpoint is at least $1/12$ away from $\lambda_k/v_t$, on the required side. On the scale of $Y$ this is at least eight. Every forced subspace lies in the corresponding clipped region. The scalar shift vanishes by equality of ranks. Average over endpoints.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=5.65cm,y=0.87cm,font=\small]
\fill[ink!8] (0,2.55) rectangle (0.66667,3.3);
\fill[rust!9] (0.83333,2.55) rectangle (1.1,3.3);
\fill[ink!8] (0.25,0.35) rectangle (1,1.1);
\fill[rust!9] (0,0.35) rectangle (0.125,1.1);
\draw[thick,ink] (0,2.55)--(1.1,2.55) (0,.35)--(1.1,.35);
\node[anchor=east] at (-0.04,2.92) {Low};
\node[anchor=east] at (-0.04,.72) {High};
\node[ink] at (.33,2.92) {$\lambda_k/v\le 2/3$};
\node[ink] at (.63,.72) {$\lambda_k/v\ge 1/4$};
\node[rust] at (.966,2.92) {Keep};
\node[anchor=east,rust] at (-.04,1.59) {Exclude};
\draw[->,rust] (-.03,1.59)--(.062,.79);
\foreach \x/\s in {0/0,0.66667/{2/3},0.83333/{5/6},1.1/{\cdots}} {
 \draw (\x,2.55)--(\x,2.43) node[below] {$\s$};}
\foreach \x/\s in {0/0,.125/{1/8},.25/{1/4},1/1} {
 \draw (\x,.35)--(\x,.23) node[below] {$\s$};}
\end{tikzpicture}
\caption{The horizontal coordinate is $\lambda_i(B_t)/v_t$. The shaded ranges for the $k$th eigenvalue leave a gap before the forced axes. The mode is selected using the shifted value $(\lambda_k+\beta_t)/v_t$.}
\end{figure}

Put $R_t=B_t(B_t+v_t I)^{-1}$. Each score on the sketch equals $h(R_t)$ with $h(r)=g(r/(1-r))$. This is smooth on $[0,1]$, including at one because $g$ is constant for large arguments. Extend $h$ smoothly with compact support. For symmetric $X,Y$ with spectra in $[0,1]$,
\begin{equation}\label{smooth}
 \nuc{h(X)-h(Y)}\le K\nuc{X-Y},\quad
 K=\frac1{2\pi}\int_\R |\xi\widehat h(\xi)|\dd\xi <\infty .
\end{equation}
Indeed integrate the derivative of $e^{\ii(1-s)\xi X} e^{\ii s\xi Y}$ from zero to one. The nuclear norm of that derivative is bounded by $|\xi|\nuc{X-Y}$ by unitary invariance. Fourier inversion gives~\eqref{smooth}. Take the larger constant for the two fixed functions.

\subsection{The changing water level}

Set $b_i=\mu_i(t_0)$ for $1\le i\le k$ and
\[
 D_*=k+\sum_{i=1}^k\log(2E_n/b_i).
\]
All $b_i$ are positive by~\eqref{fd1}--\eqref{fd2} and $\operatorname{rank} S_{t_0}>k$. We show
\begin{equation}\label{var}
 \sum_{t>t_0}\nuc{R_t-R_{t-1}}\le O(D_*).
\end{equation}
For each step first increase $v$ to its new value, then add the row, then shrink. In the ridge transform $x\mapsto x/(x+v)$, the first and third changes are negative semidefinite, the second positive semidefinite by order reversal of the inverse. Hence total nuclear change is at most twice the sum of positive trace increments plus $\tr R_{t_0}\le k+C'_{t_0}/v_{t_0}\le2k$.

Write $\Delta$ for a forward increment. For the positive increment at the new scale $v_t$,
\begin{equation}\label{positive}
 \tr\left[D_t(D_t+v_tI)^{-1}-B_{t-1}(B_{t-1}+v_t I)^{-1}\right]
 \le\sum_{i\le k}\Delta\log\mu_i+\frac{\Delta C'_t}{v_t}.
\end{equation}
For a leading index,
$\lambda_i(D_t)=\mu_i(t)-\beta_{t-1}$, since the leading eigenvalues are all at least the shrinkage. The derivative of the scalar ridge transform is at most $1/(x+v_t)\le1/(x+\beta_{t-1})$. Integrate from $\lambda_i(B_{t-1})$ to $\lambda_i(D_t)$. On the tail the derivative is at most $1/v_t$, and the sum of unshrunk tail increases is $\Delta C'_t-k\delta_t$.

The second term of~\eqref{positive} is the reason to use~\eqref{water}. By monotonicity of the shifted spectrum,
\[
 \frac{\Delta C'_t}{v_t}\le
 \sum_{i\le k}\frac{(v_t-\max(v_{t-1},b_i))_+}{v_t}
 \le\sum_{i\le k}\Delta\log\max(v_t,b_i).
\]
Both sums telescope. Since $\mu_i(n),v_n\le2E_n$, this proves~\eqref{var}.

\subsection{Paying for changes of mode}

For any mode define
$\Phi(R,P)=\topk(h(R))-\tr h(R)P\ge0$.
During a run in that mode,~\eqref{pay} charges $\eta/2$ times squared movement to the decrease of $\Phi$ at the current $R$. Between successive rows the increase with fixed $P$ is at most $2K\nuc{R_t-R_{t-1}}$ by~\eqref{smooth} and the variational formula for $\topk$. Each run begins with zero deficit at the preceding time because its internal prior is a leading subspace there and either score is nondecreasing. The first run instead starts at $t_0$ with zero deficit. Summing gives $O(D_*/\eps)$ total squared movement from the internal priors.

At a switch at time $t$, Lemma~\ref{accuracy} bounds the extra squared distance from $P_{t-1}$ to $U_{t-1}$ by
\[
 24C'_{t-1}/v_{t-1}\le24\#\{i\le k:b_i<v_t\}.
\]
Between a low-to-high change and the next high-to-low change $v$ more than doubles, since $\mu_k$ does not decrease. Thus the levels at successive changes of the same orientation more than double. For each $i$ the number of changes counted is at most $2(1+\log_2^+(v_n/b_i))$, where $\log_2^+ x=\max(0,\log_2 x)$. This gives $O(D_*)$ total extra cost. The squared triangle inequality with a factor of two combines the two parts, and the initial change at $t_0$ costs at most $2k$.

For integer inputs a nonzero order-$k$ minor of the first $t_0$ rows has absolute value at least one. Its magnitude is bounded by the product of the top $k$ singular values, by compression or the exterior power norm. By~\eqref{fd1},
\[
 \prod_{i=1}^k b_i\ge\prod_{i=1}^k\lambda_i(S_{t_0})\ge1,\qquad E_n\le ndM^2 .
\]
Consequently $D_*=O(k\log(2ndM))$, proving Theorem~\ref{main}. For arbitrary real input with a positive tail the conclusion up to this last step remains $\rec_n=O(D_*/\eps)$. We used one product bound on initial eigenvalues. Bounding each initial eigenvalue separately by the same minimum would lose a factor of order $k$.

\subsection{When the preceding answer is still accurate}\label{lazy}

There is a useful optional shortcut. After selecting the internal prior $P$, return it unchanged if
\begin{equation}\label{skip}
 E_t-\tr B_tP\le(1+\eps)(C'_t-k\beta_t).
\end{equation}
By~\eqref{fd1}--\eqref{fd2} the left side bounds the true loss above and $C'_t-k\beta_t\le C_t$. Equation~\eqref{pay} now holds with equality. The only remaining issue is the cost of a later reset, since the retained answer may violate a hard condition.

In the sketch eigenbasis, pair the missed diagonal masses on the first $k$ axes with the selected diagonal masses on the rest, splitting masses as needed. Their sums agree and equal $\|U_t-P\|_F^2/2$. The weighted sum of top minus bottom eigenvalues over pairs is $\topk(B_t)-\tr B_tP\le\eps C'_t$. In low mode a missed forced top axis has gap at least $v/6$ to any bottom axis. The remaining top axes number at most $12C'/v$. In high mode an excluded bottom axis has gap at least $v/8$ to any top axis. The other bottom axes number at most $8C'/v$. Thus in either case the squared distance remains $O(C'/v)$, which is sufficient.

One may also try $U_t$ after a failed test. Accept it if~\eqref{pay} holds with the most restrictive pointwise score, namely upper clipping at $3/4$ in low mode, or clipping to $[1/6,2]$ in high mode. For any paired top and bottom masses the score difference can only increase when the clipping interval expands. The test therefore implies~\eqref{pay} for the averaged score. Accuracy and the reset bound for $U_t$ are immediate.

\section{An integer stream that forces consecutive changes}\label{lower}

We prove Theorem~\ref{lb}. We need two directions with tiny residuals whose relative order we can change on each of many successive rows. A diagonal construction with bounded integer coordinates has limited dynamic range. Instead we use two chains of linear constraints. Their unit null vectors encode base-$b$ place values. One bounded row then controls a much smaller Rayleigh quotient.

\subsection{The initial constraints}

Put $u=\max(\eps,1/n)$, $b=n^2$, $m=\lfloor(k-1)/2\rfloor$. Work on $k+1$ coordinates with projector $J$, zero elsewhere. Use two blocks of length $m+1$, with one extra coordinate if $k$ is even. In each block insert the $m$ rows
\[
 n^2(e_i-b e_{i+1})^\top,\qquad 0\le i<m,
\]
using local indices. For the extra coordinate insert its coordinate row scaled by $n^4$. These $k-1$ rows have a two-dimensional kernel within $J$ spanned by unit vectors $z_1,z_2$ proportional to $(b^m,b^{m-1},\ldots,1)$ on their respective blocks. Let $Z$ denote the norm of that vector and $J_0=z_1z_1^\top+z_2z_2^\top$. The covariance on $J-J_0$ is at least $n^8/4$ times the identity. Indeed each unscaled chain transpose is the difference of two isometries weighted by $1$ and $b$, so its smallest singular value is at least $b-1$ when $m>0$.

For an integer $0\le D<b^{m+1}$ insert its base-$b$ digits on either block, most significant first and padded on the left by zeros. The dot product with that block's kernel vector is $D/Z$. Insert $D_0=\lceil10/u\rceil$ on the first block. At prefix $k$ the row space has projector $J-z_2z_2^\top$. The optimum is zero, so every valid output agrees with this projector almost surely.

\subsection{The forced updates}

Keep the sum of the squares of the inserted integers on each block. Call the larger and smaller sums $H,L$, initially $D_0^2,0$. For
\[
 N=\min\left\{n-k,\ 1+\left\lfloor\frac{(m+1)\log n}{20u}\right\rfloor\right\}
\]
successive rows, insert on the smaller block the digits of
\[
 D=\left\lceil\sqrt{(1+16u)H-L}\right\rceil .
\]
Then exchange the names of the blocks in the ordering. Pad to $n$ rows with zeros.

To verify this procedure, put $A=(1+16u)H-L\le17H$. Rounding increases the square by at most
\[
 2\sqrt A+1\le 2\sqrt{17H}+1
 \le(\sqrt{17}/5+1/100)uH<uH
\]
because $H\ge100/u^2$. The new larger sum is therefore between $(1+16u)H$ and $(1+17u)H$. Every digit string fits. Indeed
\[
 \sqrt{H_{\max}}\le\frac{11}{u}\sqrt{1+20u}\ n^{(m+1)/2}
 \le11n\sqrt{1+20/n}\ n^{(m+1)/2}
 <12n^{1+(m+1)/2}<b^{m+1}.
\]
The second inequality uses monotonicity of $\sqrt{1+20u}/u$, and the last uses $n\ge256$. All entries are integers of magnitude at most $n^4$. The rows are fixed independently of any output.

\subsection{Why the other coordinates cannot conceal the cost}

At a forced prefix write $s=L/Z^2$, $h=H/Z^2$ using the sums after the update. Now $0<s$, $h\ge(1+16u)s$ and $h<b^2=n^4$. Write $z$ for the smaller block's unit kernel vector and $U=J-zz^\top$. This rank-$k$ projector has residual $s$.

Let $\gamma=u/8$. The sum of squared norms of all digit rows is at most $n(k+1)b^2\le n^6$. For a vector on which we evaluate a quadratic form, split each digit row's inner product into its contributions $a,c$ from $J_0$ and $J-J_0$. The bound $(a+c)^2\ge(1-\gamma)a^2-\gamma^{-1}c^2$ gives
\begin{align*}
 S_t&\succeq(1-\gamma)\{szz^\top+h(J_0-zz^\top)\}
       +(n^8/4-8n^7)(J-J_0)\\
 &\succeq(1-\gamma)s(J+16u U).
\end{align*}
Indeed $n^8/4-8n^7>n^4$ in the stated range. This estimate allows arbitrary cross terms between the digit components.

For any projector $P_t$ of rank at most $k$, $\tr(I-P_t)J\ge1$. Approximation in expectation at this one prefix yields
\[
 (1-\gamma)s\big(1+16u\,\E\tr(I-P_t)U\big)
 \le\E L_t(P_t)\le(1+u)s .
\]
Thus $\E\tr(I-P_t)U\le9/112$ and
$\E\|P_t-U\|_F^2\le18/112$. At prefix $k$ the analogous distance is zero. Consecutive targets differ by $\sqrt2$ in Frobenius norm since their omitted directions are orthogonal. The triangle inequality in the Hilbert space of random matrices on the joint trajectory gives
\[
 \E\|P_t-P_{t-1}\|_F^2\ge
 (\sqrt2-2\sqrt{18/112})^2>1/3 .
\]
No independence or causality assumption appears here. Finally $m+1\ge k/2$, so $N\ge\frac1{40}\min(n-k,k\log(n)/\eps)$, also when $\eps<1/n$. Summing the $N$ consecutive edges proves the theorem.

The construction uses severely ill-conditioned data. It gives no corresponding lower bound for a prescribed polynomial condition number.

\section{Prescribing the next rank and the average answer}\label{round}

The preceding deterministic learner is free to pick a convenient answer. A separate rounding problem arises when the mean action is prescribed. It matters for randomized PCA~\cite{warmuth}, since a projector with mean $F$ has the same expected reward as $F$ for every fixed linear score. Sampling again from scratch can cause movement even at a constant mean.

\begin{theorem}[Prescribed rank]\label{couple}
Let $(P,L)$ have a given joint law, where $P$ is a real orthogonal projector with possibly random rank $K$ and $L$ is an integer. Let $F=\E P$, $G$ a real symmetric matrix on the same space with $0\preceq G\preceq I$, $g=\tr G=\E L$. If $L\in\{\lfloor g\rfloor,\lceil g\rceil\}$, one can extend this law by a projector $Q$ of rank $L$ such that
\[
 \E Q=G,\qquad
 \E\|P-Q\|_F^2\le16\nuc{G-F}+\E|K-L|.
\]
No independence is required. For a general law of $L$ with $r$ distinct values in $[0,d]$, assume a rank-$L$ law of mean $G$ exists. The right hand side may then be replaced by
$16r\nuc{G-F}+(16r+1)\E|K-L|$.
The dependence on $r$ in front of the first term is necessary up to constants.
\end{theorem}

\begin{proof}
A positive contraction with trace $g$ is the mean of projectors of the two indicated ranks. Partition $[0,g)$ into intervals of lengths given by its eigenvalues. For uniform $U$ in $[0,1)$, select each eigenvector whose half-open interval contains $U+j$ for some nonnegative integer $j$. An interval is hit at most once. The inclusion probabilities are its lengths, and the count is a neighboring integer with the correct mean. Condition this sampler on the given $L$ to obtain feasibility. The arbitrary-rank assertion assumes this step is possible.

Among extensions with $\E Q=G$, maximize $\E\tr PQ$. The attainable pairs of mean and objective are compact and convex, since the probability measures on the compact rank-constrained graph with the given marginal are weakly compact and convex. In the relative interior of the attainable means a supporting hyperplane to the concave optimum function gives a symmetric multiplier $Y$ such that an optimum maximizes $\E\tr(P+Y)Q$ with just the rank and original marginal fixed. Thus $Q$ is almost surely a top-$L$ projector of $P+Y$. Indeed an ordered spectral choice with ties resolved by projecting coordinate vectors is measurable, and the nonnegative deficit must have zero mean. Randomization inside ties may be needed to meet $G$. For a boundary mean, mix it with a relative interior mean and pass to a weak limit. All moments and bounds used below are continuous.

For neighboring ranks with $g<d$, subtract the $(\lfloor g\rfloor+1)$st eigenvalue of $Y$ from all eigenvalues. Both possible ranks meet the sign counts in Lemma~\ref{clipping}. The clipped matrix with both cutoffs eight is common to every outcome and has norm at most eight. Taking expectations first and applying trace duality proves the first bound. If $g=d$, $Q=I$ and the cost is $\E|K-L|$.

For the general case choose a threshold $c_j$ between eigenvalues $j$ and $j+1$ of $Y$ for each possible rank, extending to $j=0,d$ by the largest and smallest eigenvalues. Let $h$ be a continuous nondecreasing piecewise linear function with slope one on the union of $[c_j-8,c_j+8]$ and zero elsewhere. Center its range so $|h|\le8r$. For $L=j$, apply Lemma~\ref{clipping} to $Y-c_jI$. In the trace on the right one may replace its clipped matrix by $h(Y)-h(c_j)I$.

To check this replacement, let $e$ be a unit eigenvector of $Y-c_jI$ with eigenvalue $y>8$. Every omitted eigenvalue of $P+Y-c_jI$ is at most one. Project the identity
\[
 ((1+y)I-(P+Y-c_jI))e=(I-P)e
\]
onto the omitted space. It gives $\|(I-Q)e\|\le\|(I-P)e\|/y$, so $e^\top(Q-P)e\ge0$. The opposite sign holds for $y<-8$ by complementation. On the middle interval the two functions agree. Outside it the new function has at least as large a magnitude with the same sign. Consequently
\[
 \tfrac12\|Q-P\|_F^2\le\tr h(Y)(Q-P)-h(c_L)(L-K)+\tfrac12|K-L|.
\]
Take expectations, bounding the scalar shift by $8r\,\E|K-L|$ before multiplying by two.

For necessity, in dimension $r+1$ take $i$ uniform on $1,\ldots,r$ and $P_i$ diagonal on $\{i\}\cup\{i+2,\ldots,r+1\}$. Prescribe its original rank. Define $G$ by replacing $i$ with $i+1$ and averaging. Then $\nuc{G-F}=2/r$ and for $D=\operatorname{diag}(1,\ldots,r+1)$ we have $\tr D(G-F)=1$. For every rank-preserving choice,
\[
 \tr D(Q-P_i)\le \tr(I-P_i)Q=\tfrac12\|Q-P_i\|_F^2 .
\]
Indeed incoming mass has weights at most $i+1$ and outgoing mass at least $i$. The ratio is at least $r$, even for commuting input data.
\end{proof}

\paragraph{Implementation and scope.}
For finitely many source atoms $(P_s,L_s)$ of probabilities $p_s$, maximize $\sum_s p_s\tr P_s X_s$ under
$0\preceq X_s\preceq I$, $\tr X_s=L_s$, $\sum_s p_s X_s=G$.
Sample conditionally by the interval construction on the eigenvalues of $X_s$. This semidefinite program gives the desired coupling. More generally a conditional kernel exists by disintegration on compact metric spaces. Iteration works for a prescribed path of means. It does not couple all possible paths with one common random seed or give the small memory guarantee of Theorem~\ref{main}.

\subsection{Allocating a common rank budget across groups}

Let $F=\bigoplus_i F_i$ and $G=\bigoplus_i G_i$ be positive contractions on mutually orthogonal blocks. Suppose the block projector $P$ has mean $F$, with each rank $K_i$ rounded up or down from $a_i=\tr F_i$. Set $M=\sum_iK_i$ and $b_i=\tr G_i$. Another decision prescribes an integer $N$, arbitrarily correlated with $P$, rounded up or down from $\tr G$ with that mean. There is a block output of rank $N$ and mean $G$, with every block rank rounded up or down from $b_i$, satisfying
\begin{equation}\label{group}
 \E\|P-Q\|_F^2\le18\nuc{F-G}+3\E|M-N|.
\end{equation}
In particular the second term vanishes for a fixed total.

The key step is the prescribed-total problem of OpenAI~\cite[Lemma 9.1]{server}. One can apply that lemma directly, obtaining constants $48,11$ in~\eqref{group} from its scalar bound $32\|a-b\|_1+11\E|M-N|$. Here is a self-contained exchange argument giving the displayed constants.

Represent each block by one slot per dimension. In block $i$ occupy the first $K_i$ slots. This gives a random set $X$ of size $M$. Its slot means are $a_{ij}=\max(0,\min(1,a_i-j+1))$ for one-based $j$. Define $b_{ij}$ similarly. Write $a',b'$ for these vectors. Since slots in a block all move in the same direction in the mean, $\|a'-b'\|_1=\|a-b\|_1$.

Among conditional laws of a set $Y$ of prescribed size $N$ given $(X,N)$, minimize
\[
 \E|X\mathbin{\triangle}Y|+2\|\E\ind_Y-b'\|_1 ,
\]
breaking ties by smaller mismatch in the second term. The finite problem attains its minimum. If one slot $i$ has surplus and another $j$ has deficit, transfer a small probability mass $\delta$ from $i$ to $j$. A set containing $i$ without $j$ permits this in one exchange. Otherwise some positive-mass set $S$ contains both, and some positive-mass set $T$ contains neither. Since their sizes differ by at most one and $|S\setminus T|\ge2$, choose $l\in T\setminus S$. On mass $\delta$ each, exchange $i$ for $l$ in $S$ and $l$ for $j$ in $T$, preserving the source and the prescribed size. The mismatch penalty falls by $4\delta$ and the first term rises by at most $4\delta$, contradicting optimality or the tie rule. Since total expected counts agree, the mismatch is zero.

For comparison add or remove $|N-M|$ slots arbitrarily. This candidate has mismatch at most $\|a-b\|_1+\E|M-N|$. Hence the minimizing law has expected symmetric difference at most $2\|a-b\|_1+3\E|M-N|$. Slots of target mean zero or one are forced. Thus each new block count $L_i$ is a neighboring integer of mean $b_i$. Apply Theorem~\ref{couple} in each block conditional on the actual pair $(P_i,L_i)$ using the kernel for its joint law. This preserves the joint count law. Sum the bounds using $\sum_i|K_i-L_i|\le |X\triangle Y|$ and $\|a-b\|_1\le\nuc{F-G}$ to prove~\eqref{group}.

\paragraph{Why a matrix result is needed.}
For constant means one must allow an unchanged answer. Resampling independently from a chosen eigenbasis can already fail this test. Garber~\cite[Lemma 4]{garber} treats movement from a prescribed rank-one decomposition in a different norm and with spectral parameters. For rank one a stronger constant than ours follows from Winter~\cite[Proposition 5]{winter} by the conditional measurement method in Shirokov~\cite[Proposition 2]{shirokov}. We spell out this overlap to delimit the claim.

For a finite rank-one law $p_i,P_i$ put $\delta=\nuc{F-G}/2$. Winter gives a bipartite state $\Theta$ with marginals $G,F^\top$ and overlap $\langle\psi,\Theta\psi\rangle\ge(1-\delta)^2$ with the canonical purification $\psi=\operatorname{vec}\sqrt F$. Use the measurement with $M_i^\top=p_i F^{-1/2}P_i F^{-1/2}$ on the support of $F$, completing to the identity on the kernel. On $\psi$ it yields the unnormalized states $p_iP_i$ on the first system. Thus $A=\sum_iP_i\otimes M_i$ is a positive contraction accepting $\psi$ with certainty, so $A\succeq\psi\psi^*$. Measuring $\Theta$ yields states $p_i X_i$ with the same probabilities and $\sum p_i X_i=G$. Spectrally sample each $X_i$, taking its real part first if necessary. The squared movement is $2(1-\tr A\Theta)\le2\nuc{F-G}$. For higher rank, multiplying a conditional density by the desired rank can violate the upper spectral cap. Theorem~\ref{couple} enforces it.

\paragraph{Origins of the comparison.}
The prescribed rank in Theorem~\ref{couple} comes directly from the random total in~\cite{server}. The two signs in Lemma~\ref{clipping} were motivated by the split step of Claude's invariant-subspace construction~\cite[Lemma 3.2(c)]{isp}, which uses a signed operator to isolate two end spaces. Here the two losses are separated around a spectral threshold and bounded using complementary projectors. The needed quantitative argument is~\eqref{oneclip}. We do not invoke the invariant-subspace theorem or attribute this trace estimate to that construction. The streaming proof is independent of both external results. Integer volume arguments in online linear algebra also have precedent in~\cite{volume}.

\section{Exact refreshes and numerical checks}\label{tests}

\subsection{Why choosing better refresh times is insufficient}\label{refresh}

Call a rank-$k$ rule an \emph{exact refresh rule} if after each row it either keeps its preceding projector or returns an exact leading projector of $S_t$. Ties, refresh dates and the initial answer can depend on all rows. Greedy is the special case of refreshing upon the first accuracy violation. This restriction matters even when the full covariance is available.

\begin{proposition}\label{schedule}
For every $k\ge6$ let $q=\lfloor k/3\rfloor$ and $\eps=1/2$. There is a fixed stream of $O(k^2)$ integer rows in dimension $2k$, with entries bounded by $2k^3$, on which every exact refresh rule accurate at each prefix pays at least
\[
  2\sum_{r=1}^q(k-r+1)=q(2k-q+1)
\]
in squared movement. Greedy attains equality with the initialization below. Even if accuracy is required only in expectation at each prefix, expected movement is at least one third of this bound. On the same stream the algorithm of Section~\ref{algorithm} and its retention variant~\eqref{skip} each pay at most $2q$ with coordinate tie breaking and the same initialization.
\end{proposition}

\begin{proof}
Partition the coordinates into ordered groups $A,B$ of size $k$. Put $R=2k^2$, $X=R^2$. First give $R e_i$ on each axis of $A$, then $(R-1)e_i$ on each axis of $B$. A weight is the corresponding diagonal entry of $S_t$. In round $r=1,\ldots,q$ activate $B$ for odd $r$ and $A$ for even $r$.
\begin{enumerate}
\item Raise every unmarked active axis in decreasing index order with one row per axis, using $2k e_i$ in round one and $2e_i$ thereafter.
\item Mark the last axis raised, by adding the row $kR e_i$. A marked axis receives no further rows.
\end{enumerate}
The first raises give weight $(R-1)^2+4k^2=X+1$. Subsequent raises add four. Thus just before each mark the unmarked active group is strictly above the other unmarked group. Before the last raise of the round the axis about to be marked is strictly below the other group. Marks add $k^2X$. All weights after initialization are distinct \emph{across} groups, since they are zero or one modulo four according to group.

The projector at prefix $k$ must equal the coordinate space on $A$, even under marginal expected accuracy, since $C_k=0$. Until round one it stays there. Every subsequent answer commutes with both group projectors. Indeed a fresh answer splits across groups even in a tie, and retaining an answer preserves this property.

Call a round successful if the answer at its end vanishes on the unmarked coordinates of its inactive group. Given success so far, the next axis to be marked is orthogonal to the answer at the start of round $r$. Until its own raise it is excluded by every exact refresh, since the $r-1$ marks and at least $k-r+1$ unmarked axes of the opposite group outrank it. A refresh at its raise or at marking leaves zero mass on the unmarked inactive axes, since at least $k-r+1$ active axes were unmarked just before marking. Thus on the first failed round there was no such refresh and the new mark is missed entirely. This argument allows a tied leading space at the final raise to include the prospective mark only partially.

Put $U=X+2q+1$. The optimum at marking is at most $kU$ since all unmarked weights are at most $U$. Missing the mark costs at least $k^2X$. This is impossible under pathwise accuracy. Under expected accuracy the probability of first failure at round $r$ is at most $3U/(2kX)\le2/k$. A union bound gives probability at least $1/3$ of success throughout, without conditioning the accuracy guarantee on previous answers.

On that event the trace on the active group increases by at least $k-r+1$ during round $r$. Indeed, at the start only the previously marked axes there can carry mass, while at the end only previously marked axes can carry mass in the other group. For projectors commuting with the group split, squared movement is at least twice the absolute change of either group trace. On each block the squared distance is at least the absolute rank difference, and the two changes are opposite. Summation proves both lower bounds.

Start the three stated algorithms in $A$. Greedy stays there through initialization. Whenever all previous marks are included, the cost during raises is at most $kU$, while the optimum after initialization is at least $k(R-1)^2$ and $U<3(R-1)^2/2$. Greedy therefore refreshes only at marking, when the missed mark forces it to do so. This retains the $r-1$ old marks and puts the remaining dimensions entirely in the opposite group from their previous one. The cost is exactly $2(k-r+1)$.

Finally the sketch is exact. At positive cost, with $j\le q$ marks, $\mu_k\ge X$ and at least $k-j$ leading weights are at most $U$. Hence
\[
 X<v\le U+C_t/(k-j)\le 5U/2 .
\]
The initial mode is high since $v=X+(R-1)^2/k$ at the first positive cost. It stays high since $X/(5U/2)>1/3$. All positive weights exceed $v/8$. Until the first mark the gain per exchange out of $A$ is at most one. Thereafter the unmarked weights lie in $[X,U]$. The bonus $v/192>X/192>2q+1$ for $k\ge6$ therefore exceeds any gain between such axes. From a coordinate answer containing the marks, the optimizer retains all its axes except possibly when a new mark enters. Then it keeps every previous mark and exchanges at most one axis. The retention test cannot skip a wholly missed mark, so the same induction applies. Each exchange costs two.
\end{proof}

\subsection{Numerical checks and negative results}

The experiments in this section concern the preceding exact-arithmetic results. Section~\ref{checks4} checks separate steps of the bit algorithm and the exact movement construction.

\paragraph{Order of operations at zero cost.}
An earlier private edition took the residual against the entire old answer before dropping a direction. For $k=1$, a zero first row, old answer $\operatorname{span}(e_1)$ and new row $e_1+e_2$, that order leaves $\operatorname{span}(e_2)$ and incurs loss one at optimum zero. A post-review regression tested 2,986 coordinate examples in dimensions two through five. The old order lost data in 1,636 cases. The revised rule passed all rational checks and the compact implementation, which already used span completion, passed the corresponding numerical checks.

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{4.3pt}
\begin{tabular}{llrrrrrr}
\toprule
$k$& Stream & Exact & FD & Greedy & Forced & Retain & Try top\\
\midrule
2& Axes    &0&60&0&28&0&0\\
 & Tie     &510&510&4&382&4&4\\
 & Integer &35.073&36.709&1.958&21.401&5.011&5.011\\
 & Planes  &32.312&32.312&0.337&25.592&0.337&0.337\\
 & Switch  &0&40&0&32&0&0\\
\midrule
5& Axes    &0&0&0&0&0&0\\
 & Tie     &508&508&22&508&22&22\\
 & Integer &124.593&124.593&11.535&76.316&16.154&16.156\\
 & Planes  &117.509&117.509&1.004&81.692&1.003&1.004\\
 & Switch  &0&0&0&0&0&0\\
\bottomrule
\end{tabular}
\caption{Total squared projector movement on 512 rows in dimension 64. Lower is better. Exact uses the current leading subspace. FD takes the leading sketch axes. Greedy uses the full covariance and refreshes only on a violation. Forced is Section~\ref{algorithm}. Retain and Try top are the exploratory variants in Section~\ref{lazy}. Choices inside ties matter.}
\label{tab:panel}
\end{table}

\paragraph{Locked comparisons.}
We used $(k,\eps)=(2,1/2),(5,1/4)$, with sketch widths 48 and 64 respectively. The second uses no shrinkage. Axes cycles in coordinate order. Tie alternates forward and backward passes on $k+1$ axes. Integer has independent entries uniform on $\{-1,0,1\}$, with NumPy generator seed 271282. Planes cycles over $k$ disjoint pairs, taking a line at angle $8\pi t/512$ on zero-based round $t$, with coordinates scaled by 100 and rounded. Switch has three cycles of 64 coordinate rows followed by 64 rows on the first $k$ axes, and 128 final coordinate rows. The diffuse amplitudes are $100^j$ from $j=0$ to 3, and the concentrated phases have ten times that cycle's amplitude.

Greedy moved less than Forced in eight of the ten cases and tied to the displayed precision in two. On the first Axes panel the sketch moved even though a particular exact tie rule incurred zero cost. The largest positive-optimum ratio of Forced across the ten inputs was below $1.033$. The test counts a violation when residual exceeds the allowed cost by more than $10^{-7}\max(1,\tr S_t)$. None was observed for Forced. The dense reference uses relative thresholds of order $10^{-12}$ to classify rank and feasibility. The archive contains every baseline, event count and maximum tested error.

\paragraph{Two crossing examples.}
We designed two families after seeing the advantage of Greedy in Table~\ref{tab:panel}. On the 26 rows of Proposition~\ref{schedule} at $k=6$, Greedy paid 22 and Forced and Retain each paid 2. At $k=48$, on 824 rows, the respective costs were 1,296, 16 and 16. Try top paid the same as Greedy at all seven tested ranks, $6,9,12,18,24,36,48$. Without marking rows the three primary methods all paid zero. Without raises all three had equal cost. These controls reserved the same coordinates on the same schedule.

The order matters. Our first example raised axes in increasing order and replaced every later raise of size two by two unit rows. At $k=6$ on those 32 rows, Greedy still paid 22 but a schedule with hindsight paid just 2. An integer dynamic program over all 924 coordinate answers found minima of 2 and 22 on the first and second examples, respectively. It allowed every accurate hold and every exact coordinate refresh. An independent rational implementation of all seven methods on the first family and its controls agreed with the dense code on total movement and peak loss ratios to $10^{-9}$, covering 6,634 prefixes. The second family and controls added 3,980 prefixes. No accuracy violation was recorded in either grid. The schedules demonstrate a worst-case separation. On the original ten streams Greedy remains competitive.

\paragraph{A failure without forcing.}
On the ten inputs, optimizing on all axes without either hard condition gave similar movement. But on the three rows $(2,2),(1,-1),(10000,0)$ with $k=1$, $\eps=1/2$, it had a worst ratio above 136. With forcing the ratio was within $10^{-12}$ of one. After two rows the leading line lies at $45$ degrees. The third row makes a small angular error very expensive compared to the optimum. This is why~\eqref{pay} alone does not suffice.

\paragraph{Exploratory retention.}
The last two columns of Table~\ref{tab:panel} were added after seeing Greedy. A first implementation mistakenly used a zero matrix for the extra retention test when compression was disabled, despite computing the correct eigenpairs. We archived that output, passed the full covariance to the test and repeated all comparisons. The five initial methods, including the ablation, were unchanged. On 20 further Integer streams at rank two, seeds 271330 through 271349, mean movement was 51.359 for Exact, 57.596 for FD, 2.069 for Greedy, 24.708 for Forced and 5.576 for either retention variant. The worst positive-cost ratios for Greedy, Forced and Retain were respectively 1.492, 1.003 and 1.212 rounded upward. The small movement of Greedy is an important limitation of any practical reading of the theorem.

\paragraph{Independent implementation.}
A separate implementation checked Lemma~\ref{clipping} at equal ranks in 2,400 cases, including 911 zero gaps. Each mode had 1,500 forced tests. All passed at tolerance $10^{-7}$. A thin-factor implementation on 256 additional integer rows in dimension 88 with $k=2$ and $\eps=1/2$ made 209 shrinkages and five mode changes. The greatest projector discrepancy from an independently implemented dense reference was below $1.2\cdot10^{-12}$. The compact learner moved 29.277 versus 11.690 for Greedy. No hardware timing or finite-precision guarantee is inferred.

\paragraph{Exploratory tests of the other theorems.}
We generated 50 bounded integer streams for Theorem~\ref{lb} across $n=256,1024$, five ranks including one and $n-1$, and five accuracy settings. We checked the construction at 7,539 forced steps. For $k\in\{1,2,5\}$ we tested the final matrix lower bound by fraction-free elimination at every one of the 4,506 forced prefixes. All passed in integer arithmetic. On the same matrices the binary64 eigensolver returned a nonpositive minimum at 2,664 prefixes. At 1,329 prefixes its last direction had squared overlap below $0.9$ with the prescribed omitted direction. These failures concern a numerical eigensolver on severely ill-conditioned exact inputs. They cannot be used as lower bounds against all floating-point algorithms.

For Theorem~\ref{couple} we formed 1,000 finite laws by fixing a multiplier and constructing the target from maximizing projectors. The largest normalized violation over the tested inequalities was below $2.2\cdot10^{-13}$. The diagonal example attained the predicted ratios for two through sixteen ranks up to rounding error. These checks do not test the construction of an optimizer from arbitrary supplied marginals.

\section{A guarantee in bits}\label{bits}

There are two reasons why rounding the preceding algorithm to a fixed grid is problematic. A single omitted direction may require accuracy exponential in $k$. Also the selected space can change discontinuously at a spectral tie. We use a different score, compare to a nearby problem at each row and refine the omitted space only while the rank is small.

\begin{theorem}\label{finite}
For the integer streams of Theorem~\ref{main}, a deterministic one-pass algorithm attains the same accuracy and movement bounds using
\[
 O\big(d\min(d,k/\eps)\log(2ndM/\eps)\big)
 \quad\text{bits, including working storage,}
\]
and $d\,\operatorname{poly}(k,1/\eps,\log(2ndM))$ bit operations per row in the worst case. It needs neither $n$ nor $M$ in advance. It returns a compact description of a rational subspace after each row. It can also write a rational basis one column at a time within these bounds.
\end{theorem}

The answer is the orthogonal projector onto the described subspace. For instance a full-column-rank basis $V$ means $V(V^\top V)^{-1}V^\top$. Even the line through $(1,1)$ has no rational unit vector. We count the current description and scratch space, excluding a write-only output stream. Use signed binary integers and supply $q=\lceil1/\eps\rceil$ directly, or charge conversion of a rational tolerance separately. Write
\[
 e=1/q,\quad b=\min(d,64kq),\quad
 M_t=\max(1,\max_{i\le t}\|x_i\|_\infty),\quad
 B=tdM_t^2,\quad H=32qB.
\]
Within this section $B$ denotes a scalar energy bound, and $B_t,H_t$ denote the corresponding scales at time $t$. We have $\eps/2\le e\le\eps$, $H\ge64$. We use logarithmically many bits per entry for most operations. A few vectors will require more.

The integer determinant estimate and the division at rank $2k$ have precedents in streaming low-rank approximation~\cite{cw,bwz,huang,volume}. In particular Lemma 37 of~\cite{bwz} has the inverse rank-surplus exponent. Earlier low-rank summaries also use a small change of coordinates~\cite[Theorem 2.14]{volume}. Our use of these facts is to pay for precision on just $h$ omitted columns at rank $k+h$, preserve the movement comparison after filtering and account for storage during the solves.

\subsection{A bounded score with two forced bands}\label{bitstep}

Write $Y$ for the current covariance or its stored approximation, $s=\lambda_k(Y)$ and $R=\tr Y-\topk(Y)$. For a positive scale $\rho$ put
\[
 D=Y(Y+\rho I)^{-1},\qquad c=s/(s+\rho),\qquad
 \delta=H^{-10},\qquad\eta=e/4096.
\]
The choices below give $c\le2/3$. Work in the whole space or, in the early stage, on the current row span. Compute the spectrum of a nearby symmetric matrix $D'$ with $\|D'-D\|\le\delta$. Denote the ordered eigenvalues of $D,D'$ by $d_i,d'_i$ and put $c'=d'_k$. Section~\ref{algebra} explains how to use an implicitly specified exact orthogonal basis with rounded coordinates.

Force inclusion at $d'_i\ge c'+8\eta$, exclusion at $d'_i\le c'-8\eta$. On the remaining axes choose the required number of leading directions for $D'+\eta P$, with $P$ the preceding projector. Allow an objective deficit $\xi$. Write $Q$ for this intermediate answer. In particular, an approximation to the prior of operator error $\alpha_P$ adds at most $2k\eta\alpha_P$ to the deficit.

Apply Lemma~\ref{clipping} to $(D'-c'I)/\eta$ with both cutoffs equal to eight. The penalty argument there works with deficit $\xi/\eta$, since the penalized deficit of a fixed feasible answer converges to its constrained deficit. Undoing the clipping can only increase the payment. On every upper forced axis the diagonal of $Q-P$ is nonnegative and on every lower forced axis it is nonpositive. Thus
\begin{equation}\label{payment}
 \frac{\eta}{2}\|Q-P\|_F^2\le\tr D(Q-P)+\xi+2k\delta.
\end{equation}
Replacing either projector by another at Frobenius distance $v$ costs at most $(1+\eta)\sqrt{2k}\,v$ in this inequality, by expanding the square at fixed ranks. We make all such replacements before telescoping. On a segment starting at $f$, the trace payments of the actual answers satisfy
\begin{equation}\label{bitvar}
 \sum_{t=f}^l\tr D_t(P_t-P_{t-1})
 \le\tr D_f+\sum_{t=f+1}^l\tr(D_t-D_{t-1})_+ .
\end{equation}
Expand $\tr D_t(I-P_t)$ to see this, extending all early matrices by zero. On entry to a segment one can instead restart with any rank-$k$ projector in the working space and charge the incoming edge at most $2k$.

For accuracy, consider any unit eigenvector of $D$ with eigenvalue at least $c+16\eta$. Its missed mass under $Q$ is at most
\[
 z^2=\left(\frac{\delta}{8\eta-\delta}\right)^2,\qquad z\le32H^{-9}.
\]
Indeed its residual for $D'$ is at most $\delta$, and all directions where inclusion is not forced are separated by at least $8\eta-\delta$. The same estimate bounds retained mass at or below $c-16\eta$. Call these axes far. Pair missed top mass with retained bottom mass in the eigenbasis of $Y$. For a pair of near axes the eigenvalue gap of $Y$ is at most $384\eta\rho$, since the derivative of $\rho u/(1-u)$ is at most $12\rho$ there. The sum of the pair masses times their gaps equals the excess loss on $Y$. This calculation controls the intermediate answer on ordinary scales. Small early residuals require one more operation.

\subsection{Until the rank reaches twice the target}\label{earlybits}

At rank at most $k$, store independent rows and complete their span with coordinate vectors. If an independent new row lies inside the answer, exchange a completion vector with nonzero coefficient for it. Otherwise discard any completion vector before adjoining the row. Dependent rows leave the answer unchanged. This costs at most $2k$ in all.

For $k<\operatorname{rank} S_t=k+h<2k$, use $Y=S_t$ on its range. The product of its positive eigenvalues is at least one by integer minors. Bounding this product by $B^{k-1}s^{h+1}$ and by $B^k C_t^h$ gives
\begin{equation}\label{surplus}
                 s\ge B^{-k/(h+1)},\qquad C_t\ge B^{-k/h}.
\end{equation}
Choose a nondecreasing dyadic scale with $s/2\le\rho\le4s$. Test increasing powers of two from below $B^{-2k}/8$ to above $8B$ until the approximate $k$th ridge eigenvalue is at most $1/2$. Use the first such power, increased to the preceding scale if necessary. The test and its predecessor imply the bounds since the error is at most $\delta$, and $s$ is nondecreasing. Thus $1/5\le c\le2/3$.

At the old scale, adding $xx^\top$ to the old covariance $Y$ increases the ridge matrix by a positive semidefinite matrix of trace
\begin{equation}\label{ridgeinc}
 w_t=\frac{\rho x^\top(Y+\rho I)^{-2}x}
             {1+x^\top(Y+\rho I)^{-1}x}\le1
\end{equation}
by the rank-one inverse identity. If the row is dependent, this is at most $\log(1+x^\top Y^\dagger x)$, the log increase of the product of positive eigenvalues. At an independent arrival the ratio of these products is the squared distance to the old span, by a block determinant, with empty product one. Across all independent arrivals \emph{from the first row}, those ratios multiply to the Gram determinant of the independent integer rows, at least one. The last product of positive eigenvalues through this stage is at most $B_n^{2k}$. All dependent ratios are at least one. Thus the sum of~\eqref{ridgeinc} in this stage is at most $2k(1+\log B_n)$. Increasing the scale only decreases the score, and $\tr D\le2k$. This bounds~\eqref{bitvar} even at exponentially small scales.

\paragraph{Refining only the omitted directions.}
Let $J$ be the row-span projector and $W$ an orthonormal $h$-frame with $WW^\top=J-Q$. Use an approximate frame $W_0$ within Frobenius distance $H^{-12}$ of $W$. Put $\tau=H^{-40\lceil k/h\rceil}$. Apply a polynomial $f$ of the \emph{true} ridge $D$ to $W_0$ to obtain a dyadic matrix $Z$ with
\[
 \|JZ-J f(D)W_0\|_F\le\sqrt d\,\tau.
\]
The output space is
\begin{equation}\label{intersection}
               \operatorname{ran}J\cap\ker Z^\top.
\end{equation}
We specify the finite calculation in Section~\ref{algebra}. Use $0\le f\le1$ on $[0,1]$, with $|1-f|\le\tau$ on the pass interval and $f\le\tau$ on the stop interval.
\[
\begin{array}{c|cc}
 \text{test}&\text{pass}&\text{stop}\\ \hline
 d'_{k+1}< c'/2 &[0,\,0.6c'] &[0.9c',\,1]\\
 d'_{k+1}\ge c'/2 &[0,\,3/4] &[7/8,\,1]
\end{array}
\]

In the first case the entire bottom of $D'$ is forced out. The true bottom passes and the true top is stopped. Each true top eigenvector has projection onto $W$ of norm at most $11\delta$, by separation from the approximate bottom spectrum and $c\ge1/5$. In the second case each eigenvector above $3/4$ has projection onto $W$ of norm at most $13\delta$ by the same residual bound, since $3/4-(2/3+8\eta+\delta)>1/13$. In both cases
\[
 \|JZ-W\|_F\le16\sqrt d\,\delta,\qquad
 \sigma_{\min}(JZ)\ge1/2.
\]
Indeed the part outside the pass interval contributes at most $13\sqrt d\,\delta$ for $W$, the passed part at most $\sqrt d\,\tau$, and the approximation errors fit in the remainder. Therefore~\eqref{intersection} has dimension $k$. Normalizing $JZ$ multiplies its residual to the old omitted span by at most two. The projector of the output differs from $Q$ by at most $50\sqrt d\,\delta$ in Frobenius norm. Moreover $JZ$ has Frobenius norm at most $3\sqrt d\,\tau$ on the stop interval, so the omitted projector has mass at most $36d\tau^2$ there.

Pair the masses of the \emph{emitted} projector. Pairs with stopped top coordinate cost at most $36dB\tau^2$ in all, which suffices in the first case. In the second, $C_t\ge\rho/12$ since $d_{k+1}\ge c/2-2\delta$. Remaining tops have eigenvalue at most $7\rho$ in $S_t$. The total mass involving a far axis is at most $2dz^2+50d\delta$ by the diagonal change bound from Frobenius distance. Each near bottom eigenvalue is at least $\rho/6$, so near pairs have total mass at most $6C_t/\rho$. In this second case the excess is at most
\[
 36dB\tau^2+7\rho(2dz^2+50d\delta)+2304\eta C_t
 \le e C_t .
\]
For the first two terms use~\eqref{surplus}, $\rho\le12C_t$, $z\le32H^{-9}$ and $e\ge32/H$. Together they are at most $eC_t/16$. This step allows coarse approximation of a spectral decision even for a very small nonzero optimum.

\subsection{From rank \texorpdfstring{$2k$}{2k} onward}\label{latebits}

If this rank is reached, write $a$ for its first date. The same determinant argument gives $C_t\ge C_a\ge1/B_a$ for $t\ge a$. Start a new segment. Store a rounded positive semidefinite factorization $Y_a$ of rank at most $2k$ approximating $S_a$ with nuclear error at most $\zeta_a$, where $\zeta_t=H_t^{-40}$. For $t>a$ form
\[
 Z_t=Y_{t-1}+x_tx_t^\top,\quad
 \nu_t=\begin{cases}
   \lambda_b(Z_t)&b<d,\\
   0&b=d .
 \end{cases}
\]
Store a factor of $Y_t$ approximating $(Z_t-\nu_t I)_+$ with nuclear error at most $\zeta_t$, preserving rank below $b$ in the thin case. This rank cap holds initially when $b<d$. A nonzero shrink removes $\nu_t$ from exactly $b$ eigenvalues. Thus for $\beta_t=\sum_{i=a+1}^t\nu_i$ and $\alpha=\sum_{i\ge a}\zeta_i\le H_a^{-30}$ we have
\[
 S_t-Y_t=G_t+N_t,\quad 0\preceq G_t\preceq\beta_t I,\quad
 \tr G_t=b\beta_t,\quad \nuc{N_t}\le\alpha .
\]
Here $G_t$ adds up actual shrink losses. For the error sum use $H_i\ge H_a i/a$ for $i\ge a$, giving $\alpha\le H_a^{-40}(1+a/39)$.

Put $C'=\tr S_t-\topk(Y_t)$, $R=\tr Y_t-\topk(Y_t)$ and $s=\lambda_k(Y_t)$. The trace and variational identities yield
\[
 C_t-\alpha\le C'\le C_t+k\beta_t+\alpha,\qquad
 |C'-R-b\beta_t|\le\alpha .
\]
In particular $k\beta_t\le(e/64)(C'+\alpha)$, including the dense case where $\beta_t=0$. Since $\alpha/C_t\le B_a H_a^{-30}$, we have $C'\le(1+e/60)C_t$. Each of $s+\beta_t,C'$ has total downward variation at most $\alpha$. Indeed the shift compensates for shrinking the $k$th eigenvalue, and adding a row increases the leading sum by at most its energy before rounding.

Use a running maximum of upper estimates for $u=\max(s,C'/k)$ with one-sided error at most $H_t^{-20}$. The resulting scale satisfies
\[
 \frac{1}{2k B_a}\le u\le\rho\le2u.
\]
Earlier values of $u$ exceed the current value by at most $\beta_t+\alpha$. The claim follows from the bound on $\beta_t$ and the lower bound on $C'$. In particular $c\le1/2$.

Use Section~\ref{bitstep} on $Y_t$ and round the resulting frame so its projector differs from $Q$ by at most $H^{-12}$ in Frobenius norm. Far pairs before rounding cost at most $2d(B+1)z^2$. If $u=C'/k$, near pairs cost at most $768\eta C'$. Otherwise $c\ge1/3$ and each retained near bottom eigenvalue is at least $\rho/4$. Thus near pairs cost at most $1536\eta R\le1536\eta(C'+\alpha)$. The loss on $S_t$ is at most
\[
 C'+1536\eta(C'+\alpha)+2d(B+1)z^2+(B+1)H^{-12}+\alpha
 \le(1+e)C_t ,
\]
using $\tr Y_t\le B+\alpha$ and $G_t\succeq0$.

To bound movement, $\tr D_t\le k+R/\rho_t\le3k$. Add the row at the old scale, increase scale, shrink, then round. Only the first and last operations can contribute positive variation. Their contribution to $\tr(D_t-D_{t-1})_+$ is at most $w_t+\zeta_t/\rho_t$ by~\eqref{ridgeinc} and the resolvent identity. The trace lost by increasing scale is at most $(3k+1)\log(\rho_t/\rho_{t-1})$, since the derivative with respect to $\log\rho$ is $-D(I-D)$. Shrinking decreases the trace by at most $b\nu_t/\rho_t$ by scalar differentiation. Telescoping gives
\[
 \sum_{t>a} w_t\le 3k+(3k+1)\log(\rho_n/\rho_a)
                +\sum_{t>a}(b\nu_t+\zeta_t)/\rho_t.
\]
We have $\rho_n\le4B_n$, $b\beta_t\le2k\rho_t$ and $b\beta_n\le3B_n$. The right-endpoint sum for the decreasing integrand gives
\[
 \sum_{t>a}\frac{b\nu_t}{\rho_t}\le
 \int_0^{b\beta_n}\frac{dx}{\max(1/(2k B_a),x/(2k))}
 \le 2k(1+\log(3B_n B_a)).
\]
All rounding terms together cost at most $4kB_a\alpha$ in this trace argument.

Finally use~\eqref{payment} and~\eqref{bitvar} in both segments. Compute the free objective to deficit $\delta$ apart from the prior approximation. In the early segment carry a rounded frame for the unfiltered $Q$ as the next prior. Its distance from the preceding actual answer is $O(\sqrt d\,H_{t-1}^{-10})$. In the late segment the prior comes from the stored output. The additional errors in~\eqref{payment}, including transfer to emitted projectors, are $O(kd(H_t^{-10}+H_{t-1}^{-10}))$ per internal edge. Their sum is bounded since $H_t\ge32td$. Charging restarts and dividing by $\eta/2$ gives the desired movement, with no $\log q$ in that estimate.

\subsection{Finite computation and storage}\label{algebra}

We give implementation details because an order-$k$ array with $k$ additional bits per entry could already be too large when $d$ is comparable to $k$. All fixed precision grids can use integer multiples of $\lceil\log_2 H\rceil$ for their bit lengths.

\paragraph{Integer coordinates.}
Until conversion retain $I$, an ordered list of $r$ pivot coordinates at rank $r\le2k$. Retain the corresponding columns $L=S_t[:,I]$ and the invertible principal submatrix $C=S_t[I,I]$. The identity $S_t=LC^{-1}L^\top$ follows from the rank and agreement on the pivot columns, or the vanishing Schur complement. An incoming $x$ belongs to the old range precisely when $x=LC^{-1}x_I$. If not, choose a coordinate $j$ with nonzero residual. Before adding the new outer product, recover the old column $LC^{-1}L[j,:]^\top$ there. Append $j$ to $I$ and update all retained columns. Restriction to the enlarged list is injective on the enlarged range by the residual test. This includes the empty initial list. All retained entries are small integers.

Put $G=L^\top L$. Direct multiplication gives
\[
             D_\rho=L(G+\rho C)^{-1}L^\top,\qquad
             J=LG^{-1}L^\top .
\]
We can apply these operators to dyadic vectors to $O(k\log H)$ bits of precision in $d\,\operatorname{poly}(k,\log H)$ bit operations and $O(dk\log H)$ bits. Here and below the vector entries have at most $O(k\log H)$ integer bits as well. Form the short right side and clear common dyadic denominators. Compute one Cramer coefficient at a time. Each determinant has order at most $2k$ and inputs of $O(k\log H)$ bits, hence length $O(k^2\log H)$ by determinant expansion. Never store the entire cleared matrix at that precision.

For clarity, compute residues by elimination modulo one small prime at a time, generating scaled entries from $G,C$ and the right side. A singular reduction gives determinant zero modulo that prime. Incremental Chinese remaindering recovers the integer once the product exceeds twice the magnitude bound. The elementary prime counting bound supplies enough primes of size polynomial in $k\log H$, found even by trial division. A modular matrix and a constant number of reconstructed integers require $O(k^2\log H)$ bits. Divide the numerator by the denominator and store just the rounded coefficient. Its integer length is $O(k\log H)$ since $G+\rho C\succeq G$ and $\lambda_{\min}(G)\ge\|G\|^{1-r}$ by integrality. Multiplying by $L$ needs only $O(\log H)$ guard bits. For exact pivot tests and old columns retain integer numerators over a common determinant of $C$, now of length $O(k\log H)$. Gram minors implement the rank and exchange tests at rank at most $k$.

An orthonormal basis $U$ of the range can be approximated one column at a time. Project a column of $L$ off its predecessors and multiply the residual by their Gram determinant. By Cramer's rule the result is a nonzero integer vector of entry length $O(k\log H)$. Normalize by bisection of a square root. Only one such long vector is needed. Store all columns to ordinary precision, meaning $H^{-c_0}$ for a sufficiently large absolute constant $c_0$. Use the applications above to compute $U^\top D_\rho U$ and, at conversion, $U^\top S_a U$ to ordinary precision. Norms of the ambient operators are at most $B+1$, so the basis approximation costs only polynomial factors in $H$. There are $O(k\log H)$ scale trials.

\paragraph{The precision of an omission.}
Choose $\theta$ midway between the two specified bands, from the stored dyadic spectrum. Use the polynomial
\[
 f(u)=\sum_{j=0}^{\lfloor m\theta\rfloor}\binom{m}{j}u^j(1-u)^{m-j}.
\]
Both gaps are bounded below by an absolute constant. The binomial tail inequality therefore gives the stated $\tau$ errors with $m$ a sufficiently large constant times $\lceil k/h\rceil\lceil\log_2 H\rceil$. Apply and accumulate the powers one column and one summand at a time. Both $D$ and $I-D$ are contractions. With per-application Euclidean error at most $\tau 2^{-2m}/(m+1)^2$ the errors add along the powers, and the binomial coefficients sum to $2^m$. Using a common dyadic grid and accounting also for the last sum requires $O(m+\log H)$ bits per entry, including guards. This gives the asserted accuracy for $Z$. In particular $Z$ occupies only
\[
         O(dh\lceil k/h\rceil\log H)=O(dk\log H)
\]
bits. Its precision has been allocated to the omitted part alone.

If basis columns are wanted, take the full-row-rank $h$ by $r$ matrix $Z^\top L$. Choose $h$ pivot columns by Gram tests, set each free coordinate in turn to one with the others zero, and solve for the pivot coordinates. Entries before solving have $O(\lceil k/h\rceil\log H)$ bits on a common grid. After clearing denominators, determinants for the solves have $O(k\log H)$ bits. Compute these determinants one at a time as above. Clear the common solution denominator and multiply by $L$ to write one integer basis column at a time. This expands~\eqref{intersection}. The remaining regimes already supply explicit bases.

\paragraph{Ordinary precision without an eigenvalue gap.}
Here all short matrices have order $m=O(b)$ and norms bounded by fixed powers of $H$. For any fixed requested exponent $c_0$, a symmetric input can be diagonalized to backward error $H^{-c_0}$, with the underlying orthogonal matrix approximated to the same tolerance. We include the elementary argument to specify the working space.

On the current dyadic matrix choose a largest off-diagonal entry in magnitude. An exact Jacobi rotation of the selected pair reduces squared off-diagonal norm by twice the squared entry, at least a $1/m^2$ fraction when nonzero. Store a symmetrically rounded update and a rounded running product of rotations. For a nonzero off-diagonal $b_0$ and diagonals $a_0,d_0$, the small rotation has tangent of magnitude
\[
 \frac{2|b_0|}{|a_0-d_0|+\sqrt{(a_0-d_0)^2+4b_0^2}} .
\]
Choose the sign to eliminate the entry, resolving ties deterministically. Use the identity when already diagonal. On a grid of $O(\log H)$ bits a nonzero denominator is at least inverse polynomial in $H$. Bisection with a sufficiently large constant multiple of that precision computes the rotation and normalization. This also handles a zero diagonal difference.

For any fixed $L_0$ we can make each update error in Frobenius norm at most $H^{-L_0}$ relative to the exact rotation selected on the current rounded input. Norms grow by at most the sum of those errors, by orthogonal invariance. The new off-diagonal norm is at most $1-1/(2m^2)$ times the old one, plus $H^{-L_0}$. After $N=O_{c_0}(m^2\log H)$ steps it is at most
\[
 \exp(-N/(2m^2))\|A_0\|_F+2m^2 H^{-L_0}
\]
for initial matrix $A_0$. The same sequence of ideal rotations applied to the initial matrix differs from the rounded trajectory by at most $NH^{-L_0}$, and the stored product approximates their product with the same error bound. Choosing the two constants sufficiently large proves the claim. The ideal orthogonal matrix and stored diagonal describe an exact nearby eigensystem. Sorting merely permutes the columns. This needs $O(m^2\log H)$ bits. Orders zero and one need no rotations.

\paragraph{Tall factors and ties.}
For $F$ with $d$ rows and $m=O(b)$ columns, diagonalize $F^\top F$ to operator error $r_0$. Retain approximate eigenvalues $a_i>\theta_0$ with $r_0<\theta_0/2$. For the ideal orthogonal columns $v_i$ the Gram matrix of the retained $Fv_i/\sqrt{a_i}$ differs from the identity by at most $r_0/\theta_0$ in norm. The discarded part of $F$ has squared norm at most $\theta_0+r_0$. Polar normalization of the retained columns changes them by at most $2r_0/\theta_0$ and preserves their span. This normalization need only be used in the proof. Calling the ideal orthonormal result $U$, we have
\[
 \|FF^\top-U\operatorname{diag}(a_i)U^\top\|
 \le\theta_0+r_0+O((1+\|F\|^2)r_0/\theta_0),\qquad
 \|(I-UU^\top)F\|\le\sqrt{\theta_0+r_0}.
\]
Choose $\theta_0$ sufficiently small and then $r_0$ sufficiently small compared with $\theta_0$, both inverse fixed powers of $H$. The displayed errors and the difference between computed columns and $U$ can meet any ordinary tolerance.

Append the new row as a column to the old factor. Apply this rule, subtract the approximate $b$th level in the thin case, filling missing levels by zero, and take positive parts. A covariance error $\lambda$ in operator norm changes the shift by at most $\lambda$. Taking the positive part is nonexpansive in Frobenius norm as metric projection onto the positive semidefinite cone. The nuclear error after shrink is therefore at most $2d\lambda$ before the last rounding. Multiply the kept columns by the square roots of the retained weights and round at sufficient ordinary precision to meet $\zeta_t$. The thin branch keeps at most $b-1$ columns. In the dense branch $d+1$ input columns cannot yield more than $d$ retained columns since $r_0<\theta_0$. Initial conversion uses the small matrix in the exact rank-$2k$ span, keeping at most $2k$ columns. To estimate the scale use the \emph{stored} factor, the exact energy and the approximate eigenvalues, adding an upper error allowance small enough to meet the one-sided bound.

For the late answer apply the tall calculation jointly to the current factor and the old rounded answer basis $V$. Keep singular values of $V$ between $1/2$ and $2$ by returning sufficiently accurate approximations to orthonormal columns. At a restart use coordinate axes. The resulting ideal range has dimension at least $k$. It contains both input factors up to an arbitrarily small ordinary projection error. In this range form the compressed covariance and the projector $P'$ onto the projected columns of $V$. Their Gram matrix is well conditioned, so its inverse can be found by the same small diagonalization. The missed norm of the normalized $V$ is at most twice the projection error on $V$, giving arbitrarily small projector displacement. Here $P'$ is itself an orthogonal projector. We use~\eqref{payment} with $P'$ and transfer back to the original answer.

The score of the compressed covariance, extended by zero, approximates the full score by the resolvent identity and $1/\rho\le2kB_a$. Diagonalize on the short coordinates, set negative approximate levels to zero and transform to nonnegative dyadic ridge eigenvalues. These specify $D'$ in the nearby ideal frame. Extra zero directions outside this range do not alter its $k$th level. They are either forced out or free. In the free problem the compressed objective $D'+\eta P'$ is positive semidefinite, with enough directions inside, so exterior zeros cannot improve the maximum. In the early segment use the exact range of $L$ and diagonalize the compressed ridge $U^\top D_\rho U$ directly from the integer solves. Forming it from a coarsely rounded covariance could fail for tiny $\rho$. The preceding actual answer lies in the expanding row span, so one may use it as the ideal early prior. Its rounded unfiltered approximation enters only through the objective error.

In both cases compare stored levels exactly for the two forcing decisions. Approximate the remaining objective in those coordinates and use the required number of leading columns of its nearby diagonalization. An operator error $\lambda$ costs at most $2k\lambda$ in value by the variational principle, even at a tie. Use the separate previous-grid error in~\eqref{payment} when $H$ increases. Multiply the represented bases to obtain the output or the initial omitted columns at the requested accuracy. Apart from the iterations already bounded, only a fixed number of polynomial precision losses occur. All ordinary calculations therefore use $O(\log H)$ bits per entry. Tall products use scans of $d$ rows and short matrices use $O(b^2\log H)$ bits, within the bound since $b\le d$. The separate integer solves and filtered columns were accounted for above. This proves Theorem~\ref{finite}.

\section{How far can one row move the exact answer?}\label{train}

There is a separate issue with insisting on exact optimality. Woodruff and Zhou~\cite[Lemma 2.1 and Theorem 2.2]{wz} state a bound of 8 for one insertion and an $O(n)$ total for dynamic streams. The single-step assertion also appears in~\cite[Theorem 7.33]{gemini}. We give counterexamples with strict gaps at every charged comparison. No deletion is needed. The point in the arguments that fails is the inference from agreement of two covariance operators on a subspace to common spectral directions there. For example, $\operatorname{diag}(3,2,1)$ and its update by the all-ones matrix agree on the line through $(1,-1,0)^\top$ inside the old leading plane, but that line is not invariant. Interlacing of eigenvalues alone does not repair the inference.

\begin{theorem}\label{exact}
Let $1\le k<d$. For $n>k$ put $p=n-k$ and $w=\min(k,d-k,p)$. Over length-$n$ real streams the supremum of one squared change between consecutive unique exact answers is $2w$. This holds even for integer streams of unrestricted magnitude. The worst-case minimum of $\rec_n$ over all exact answers, with hindsight, is
\[
                         \Theta(pw) .
\]
The lower order holds with integer entries of magnitude at most $n^{O(1)}\exp(O(w))$. For $n\le k$ the offline minimum is zero. Even binary rows with two ones each can force $\Omega(n\log k)$ when $d=3k$, $n=3k-1$, with polynomial online condition number.
\end{theorem}

This theorem concerns exact leading projectors. It invalidates the cited exact bounds uniform in $k$ and the use of constant movement as a general proof step. It does not disprove the stated rates for approximate answers. Neither of our approximation algorithms requires such a step.

\subsection{A sequence of interlacing spectra}

For the upper bound choose one completion until the rank reaches $k$, using the future rows if needed. From then on consecutive leading spaces lie in the current row span. Two $k$-spaces inside a space of dimension $s$ intersect in dimension at least $2k-s$. Hence a change at $t>k$ costs at most $2\min(k,d-k,t-k)$. A unique old optimum requires old rank at least $k$, so the same dimension bound holds for any such single step.

For the lower bound use $2m$ active axes of which $m$ are retained. Fix $q\ge64$, $r=q^2$. At stages $t=0,\ldots,m$, prescribe centered eigenvalues
\[
       r^{2j+t},\qquad -q r^{2j-t},\qquad 0\le j<m .
\]
We add a fixed scalar on all these axes within each block. The centered lists at $t$ and $t+1$, sorted in increasing order as $\alpha,\beta$, strictly interlace, with $\alpha_i<\beta_i<\alpha_{i+1}$ and $\beta_{2m}>\alpha_{2m}$.

We recall the classical inverse interlacing construction~\cite[Theorem 1.1]{interlace}. In the old eigenbasis set
\[
 x_i^2=(\beta_i-\alpha_i)\prod_{l\ne i}
               \frac{\beta_l-\alpha_i}{\alpha_l-\alpha_i}.
\]
These numbers are positive. Partial fractions give
\[
 \frac{\prod_l(z-\beta_l)}{\prod_l(z-\alpha_l)}
      =1-\sum_l\frac{x_l^2}{z-\alpha_l}.
\]
By the determinant lemma a row with these coordinates realizes the transition. The unit new eigenvector $v_j$ at $\beta_j$ has
\[
 |v_j(i)|^2=\frac{x_i^2y_j^2}{(\beta_j-\alpha_i)^2},\qquad
 y_j^2=(\beta_j-\alpha_j)\prod_{l\ne j}
                    \frac{\beta_j-\alpha_l}{\beta_j-\beta_l}.
\]
Indeed the vector is proportional to $(x_l/(\beta_j-\alpha_l))_l$, and the derivative of the quotient at $\beta_j$ is $1/y_j^2$. The overlap identity is the singleton case of~\cite[Lemma 3.4]{gebert}. Logarithmic overlap sums related to our path calculation occur in the Anderson integral~\cite[Theorem 3.7]{anderson}.

For $0\le j<m-t$ match the positive level $A=r^{2j+t}$ with the negative level of index $j+t$. Denote their sorted indices by $J,I$ respectively. Divide both lists by $A$, which does not change the overlaps. Then
\[
 \alpha_I=-q,\qquad \alpha_J=1,\qquad
 \beta_I=-1/q,\qquad \beta_J=q^2 .
\]
Isolating $I,J$ in the products gives
\[
 |v_J(I)|^2=\frac{(q-1)^2}{q^2-q+1}
 \prod_{l\ne I,J}\left(1+
 \frac{(\beta_l-\alpha_l)(\beta_J-\alpha_I)}
      {(\alpha_l-\alpha_I)(\beta_J-\beta_l)}\right).
\]
The intermediate factors exceed one. For an outer negative level $-qX$ and an outer positive level $X$, respectively, with $X=r^{2u}$, $u\ge1$, the losses from one are
\[
 \frac{(q-1/q)X(r+q)}{q(X-1)(r+X/q)}
 \le\frac{4q^3}{X},\qquad
 \frac{(r-1)X(r+q)}{(X+q)r(X-1)}
 \le\frac{4q^2}{X}.
\]
Summed over both sides the loss is at most $4(q^3+q^2)/(q^4-1)\le5/q$. The leading factor is at least $1-2/q$. Each matched squared overlap is therefore at least $1-7/q$.

The movement is twice the sum of all squared overlaps between old negative and new positive directions. The matched entries alone give
\begin{equation}\label{trainpay}
                 2(m-t)(1-7/q).
\end{equation}
At $t=0$, $m=5$, $q=64$ this exceeds 8. For fixed $n$ take $m=w$ and only the first transition. Leave unused axes at zero. At stage zero shift the active block by $-\alpha_1 I$ so the old active matrix is positive semidefinite of rank $2m-1$. Its factor needs just $2m-1$ rows. Add $k-m$ fixed stronger directions, one row each, before the transition. This takes $k+m\le n$ rows including the insertion. Pad with zeros. Both cutoffs are strict, even when $m=1$. Sending $q$ to infinity proves the single-step supremum. Integers suffice by approximating the rows by rationals and scaling all rows together, since both cutoffs are strict.

\subsection{Many insertions without a deletion}

Fix $q=64$. If $p=1$, take $2e_i$ for $i<k$, then $e_k$, then $2e_{k+1}$. Both cutoffs are strict and the cost is two. Otherwise set $m=\min(k,d-k,\lfloor p/2\rfloor)\ge w/3$. Write $A_t$ for the centered matrices above, with $\|A_t\|\le L/8$ for $L=8r^{4m}$. Set up $k-m$ fixed axes, one row each of squared norm $(n+2)L$. Each block $u=1,2,\ldots$ uses $3m$ insertions. First use $2m$ rows to bring the active covariance to $uLI+A_0$. In the first block this is positive definite. In each subsequent block its difference from $(u-1)LI+A_m$ is positive definite, so the rows of a square root suffice. Then insert the $m$ rows realizing the prescribed transitions. The fixed axes dominate throughout. The number of complete blocks is $\lfloor(p+m)/(3m)\rfloor\ge p/(6m)$. Pad with zeros. Summing~\eqref{trainpay} gives at least $(1-7/q)m(m+1)$ per block, proving the order.

For integer data multiply all rows by $R=\lceil10^6 n^3 L\rceil$ and round to nearest integers. Analyze after dividing by $R$. Before scaling, each row has norm at most $\sqrt{(n+2)L}$ and support of size at most $2m$. Summing the outer-product errors bounds every covariance perturbation by
\[
 \omega=n\left(\frac{\sqrt{2m(n+2)L}}{R}+
                  \frac{2m}{4R^2}\right)\le10^{-4}/n .
\]
At every counted endpoint the original cutoff gap is at least one. Each perturbed leading unit eigenvector has projection onto the old lower space of norm at most $\omega/(1-\omega)$ by its eigenvalue equation. The two leading projectors thus differ in Frobenius norm by at most $4\sqrt k\,\omega$. Each counted unsquared distance decreases by at most $8\sqrt k\,\omega$. Its original value is at least $\sqrt{2(1-7/q)}$, so at least a quarter of the squared movement remains. This gives the claimed magnitude bound.

\subsection{A binary path}

Use the rows $e_i+e_{i+1}$ in order for $1\le i<3k$. With $s$ incident vertices, the nonzero eigenvalues and unit eigenvectors on those vertices are
\[
 \lambda_j(s)=2+2\cos(j\pi/s),\qquad
 u_j^{(s)}(a)=\sqrt{2/s}\sin((a-1/2)j\pi/s),\quad
 1\le j<s,\quad 1\le a\le s .
\]
Extend by zeros. These formulas follow by the endpoint recurrence for the tridiagonal covariance and summing squared sines. Any subset of the rows forms disjoint paths. On each path the largest singular value is at most two and the smallest nonzero one is $2\sin(\pi/(2s))\ge2/s$.

For $2k\le s<3k$ the new row $x=e_s+e_{s+1}$ gives
\[
 (\lambda_j(s+1)-\lambda_i(s))
 \langle u_i^{(s)},u_j^{(s+1)}\rangle
 =\langle u_i^{(s)},x\rangle\langle x,u_j^{(s+1)}\rangle .
\]
For $i>k\ge j$ with $i-j=l\le\lfloor k/4\rfloor$, both angles $\theta=i\pi/s$, $\phi=j\pi/(s+1)$ lie in $[\pi/5,3\pi/4]$. The two factors on the right have moduli $\sqrt{2/s}\sin(\theta/2)$ and $\sqrt{2/(s+1)}\,4\sin(\phi/2)\cos^2(\phi/2)$. Their product is at least an absolute constant times $1/s$. The gap is positive and at most $2\pi(l+1)/s$. There are $l$ such pairs for each $l$. This gives a lower bound of order $\sum_{l\le k/4}l/(l+1)^2=\Omega(\log k)$ on every one of $k$ successive insertions.

In fact the leading coefficient on these insertions can be read off directly. Write $\psi=\pi k/s$. Uniformly on the indicated pairs, $\theta,\phi=\psi+O(l/s)$ and $\theta-\phi=\pi(l+j/(s+1))/s$. The preceding identity and the sine difference formula give
\[
 |\langle u_i^{(s)},u_j^{(s+1)}\rangle|
 =\frac{\sin\psi}{\pi(l+k/s)}+O(1/s).
\]
Indeed the numerator is $(2\sin^2\psi+O(l/s))/s$, and the gap is $2(\sin\psi+O(l/s))(\theta-\phi)$ with the mean sine bounded away from zero. Replacing $j/(s+1)$ by $k/s$ in the reciprocal costs $O(1/s)$. The errors after squaring sum to $O(1)$ since there are $l$ terms of size $O(1/l)$ before squaring. For $l>k/4$ the angular gap and eigenvalue gap are bounded below by constants, giving $O(s^{-1})$ per amplitude and $O(1)$ total squared mass. The two remaining old null directions in the enlarged path contribute at most two in total by orthogonality. Thus the squared change at this insertion is
\[
                  \frac{2}{\pi^2}\sin^2(\pi k/s)\log k+O(1).
\]
This proves the binary assertion of Theorem~\ref{exact}.

\section{Checks of the bit and exact-movement arguments}\label{checks4}

We fixed the inputs and decisions separately for each set of checks. The archive retains first attempts, exact records, controls and verification programs. These are component tests. They do not benchmark the space or running time of a full implementation of Theorem~\ref{finite}.

\paragraph{Keeping integer columns.}
On four dependent and independent mixtures of length 64 in dimensions $5,9,17,31$, every reconstructed covariance agreed with the direct integer sum. All 48 ridge actions agreed with dense rational solves, including six at rank zero. Four determinants recovered one prime at a time agreed with direct elimination. A control tried to corrupt a column before one existed on two streams. We retained those exceptions and moved the control to the first nonempty summary. All four corruptions were then detected.

\paragraph{Omission accuracy.}
In a block of length $m+1$, take the rows $a e_i-e_{i+1}$ for $1\le i\le m$ and then $e_1$. We used $m=2,4,8,12,16$, $a=8,31,127$ and direct sums of $h=1,2,4$ identical blocks with $k=hm$. These are 15 distinct blocks replicated at three multiplicities. Start with the direction proportional to $(a^{-m},\ldots,a^{-1},1)$ per block. The chain annihilates it before the last row. We compared four omissions at relative tolerance $1/8$, certifying the optimum by tridiagonal determinants and bisection. At scale $a^2$ we applied the binomial filter at cutoff $1/4$ to a direction rounded to 12 fractional bits. The degree was $N=64+32m\lceil\log_2 a\rceil$. The equivalent power polynomial was evaluated with $4N+64$ fractional bits. This is a separated test, with a prescribed cutoff.
\[
\begin{array}{lrrrr}
 \text{omission}&\text{last axis}&\text{12 bits}&\text{geometric}&\text{12 bits followed by filtering}\\
 \text{failures out of 45}&45&39&0&0
\end{array}
\]
An independent calculation using powers of a positive inverse and filter error bounds agreed on all 180 decisions. The unrounded geometric vector succeeds here using the known form of the input.

\paragraph{Late rounding.}
On repeated coordinate passes followed by random integer rows, we compared the new rule with 30 or zero fractional bits in the sketch factor, unrounded binary64, exact leading PCA and Greedy. Eigensolvers and answer selection used binary64. Among 642 prefixes from the two rank transitions onward, no method exceeded its loss tolerance. At $(k,d,e)=(1,72,1)$ the 30-bit sketch made 117 nontrivial shrinks, had peak ratio $1.0141$ and moved $23.33$. At $(3,12,1/2)$ its peak ratio was $1$ to displayed precision and movement $27.84$. The zero-bit controls moved $48.65$ and $40.88$. Greedy never moved. The only payment deficit above $10^{-6}$ was for unregularized exact PCA, which is outside the comparison in~\eqref{payment}. No fixed working precision is recommended by these tests.

\paragraph{An exact check above eight.}
We computed all overlap squares by rational arithmetic at $q=4,16,64$ and $m=1,2,5,8,12$ in Section~\ref{train}. All 84 transitions passed the secular and row and column sum checks, and deliberately corrupted sums failed. The first change at rank five was $5.82376$, $8.87501$ and $9.71838$, respectively. For $q=64$ the rational value lies strictly between $9.718384068271$ and $9.718384068273$. A separate calculation solved for the inserted rows and diagonalized their cumulative covariances at 384 decimal digits. It matched all 15 rational changes for $m=2,5,8$ and $q=64$ within $10^{-20}$. The controls gave zero and two. For the binary path, all 124 changes at $2k\le s<3k$, $k=4,8,16,32,64$, matched dense diagonalization within $4\cdot10^{-14}$. No one of these finite path changes exceeded eight. Its asymptotic lower bound follows from the sum in the proof.

\paragraph{Limitations.}
Theorem~\ref{finite} gives polynomial bit time and explicit workspace control. The large guard precisions and repeated solves leave room for faster algorithms. The dependence of optimal approximate movement on a small magnitude cap and its saturated range in general dimensions remain open here. Theorem~\ref{exact} treats exact optimality alone. Priority has not been established.


\begin{thebibliography}{10}
\bibitem{wz} David P. Woodruff and Samson Zhou.
\href{https://proceedings.iclr.cc/paper_files/paper/2026/file/b14d76c7266be21b338527cd25deac45-Paper-Conference.pdf}{Consistent Low-Rank Approximation}.
ICLR 2026. Theorems 1.1--1.4 and Appendix D.
\bibitem{hy} Satoshi Hara and Yuichi Yoshida.
\href{https://proceedings.mlr.press/v300/hara26a.html}{Consistent PCA and Spectral Clustering}.
AISTATS 2026, PMLR 300, 910--918.
\bibitem{lv} Silvio Lattanzi and Sergei Vassilvitskii.
\href{https://proceedings.mlr.press/v70/lattanzi17a.html}{Consistent $k$-Clustering}.
ICML 2017, PMLR 70, 1975--1984.
\bibitem{petrels} Yuejie Chi, Yonina C. Eldar and Robert Calderbank.
\href{https://arxiv.org/abs/1207.6353}{PETRELS: Parallel Subspace Estimation and Tracking by Recursive Least Squares from Partial Observations}.
arXiv:1207.6353, 2012.
\bibitem{fd} Mina Ghashami, Edo Liberty, Jeff M. Phillips and David P. Woodruff.
\href{https://doi.org/10.1137/15M1009718}{Frequent Directions: Simple and Deterministic Matrix Sketching}.
SIAM Journal on Computing, 2016.
\bibitem{volume} Vladimir Braverman, Petros Drineas, Cameron Musco, Christopher Musco, Jalaj Upadhyay, David P. Woodruff and Samson Zhou.
\href{https://arxiv.org/abs/1805.03765}{Near Optimal Linear Algebra in the Online and Sliding Window Models}. arXiv:1805.03765v6.
\bibitem{server} OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/Squared-logarithmic-randomized-k-server-on-arbitrary-metrics-September-24-2026/Squared-logarithmic-randomized-k-server-on-arbitrary-metrics-September-24-2026.pdf}{Squared-logarithmic randomized $k$-server on arbitrary metrics}.
24 September 2026. Section 9, Lemma 9.1.
\bibitem{isp} Claude, Anthropic.
\href{https://github.com/anthropics/formal-math/blob/main/isp-hilbert-spaces/paper.tex}{A counterexample to the invariant subspace problem on $\ell^2$}.
2026. Section 3, Lemma 3.2(c).
\bibitem{warmuth} Manfred K. Warmuth and Dima Kuzmin.
\href{https://www.jmlr.org/papers/v9/warmuth08a.html}{Randomized Online PCA Algorithms with Regret Bounds that are Logarithmic in the Dimension}. Journal of Machine Learning Research 9, 2287--2320, 2008.
\bibitem{garber} Dan Garber.
\href{https://arxiv.org/abs/1605.06203}{Faster Projection-free Convex Optimization over the Spectrahedron}.
arXiv:1605.06203v1, 2016. Lemma 4.
\bibitem{winter} Andreas Winter.
\href{https://arxiv.org/abs/1507.07775}{Tight uniform continuity bounds for quantum entropies: conditional entropy, relative entropy distance and energy constraints}. arXiv:1507.07775v6, 2016. Proposition 5.
\bibitem{shirokov} M.~E. Shirokov.
\href{https://arxiv.org/abs/2404.07978}{On average output entropy of a quantum channel}.
arXiv:2404.07978v1, 2024. Proposition 2.
\bibitem{gemini} David P. Woodruff et al.
\href{https://arxiv.org/abs/2602.03837v3}{Accelerating Scientific Research with Gemini: Case Studies and Common Techniques}.
arXiv:2602.03837v3, 2026. Section 7.5.2, Theorem 7.33.
\bibitem{cw} Kenneth L. Clarkson and David P. Woodruff.
\href{https://kenclarkson.org/one_pass/p.pdf}{Numerical Linear Algebra in the Streaming Model}.
STOC 2009. Full version, Lemma 4.1.
\bibitem{bwz} Christos Boutsidis, David P. Woodruff and Peilin Zhong.
\href{https://arxiv.org/abs/1504.06729v4}{Optimal Principal Component Analysis in Distributed and Streaming Models}.
arXiv:1504.06729v4, 2016. Lemma 37.
\bibitem{huang} Zengfeng Huang.
\href{https://proceedings.mlr.press/v80/huang18a.html}{Near Optimal Frequent Directions for Sketching Dense and Sparse Matrices}.
ICML 2018, PMLR 80, 2048--2057. Lemmas 5--6.
\bibitem{interlace} Ricardo S. Leite and Carlos Tomei.
\href{https://arxiv.org/pdf/2108.06285}{A geometric approach to spectrum interlacing}.
arXiv:2108.06285, Theorem 1.1.
\bibitem{gebert} Martin Gebert.
\href{https://arxiv.org/abs/1705.02796v2}{On an integral formula for Fredholm determinants related to pairs of spectral projections}.
arXiv:1705.02796v2, 2018. Lemma 3.4.
\bibitem{anderson} Martin Gebert, Heinrich K\"uttler and Peter M\"uller.
\href{https://arxiv.org/abs/1302.6124v3}{Anderson's orthogonality catastrophe}.
arXiv:1302.6124v3, 2014. Theorem 3.7.

\end{thebibliography}
\end{document}